%% file: Deterministic5 copy/main.tex
\documentclass[letterpaper,11pt]{article}
\usepackage{preamble}
\usepackage{thm-restate}
\usepackage{needspace}
\BeforeBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{restatable}{\Needspace{5\baselineskip}}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{figblue}{HTML}{0072B2}
\definecolor{figorange}{HTML}{D55E00}
\definecolor{figgreen}{HTML}{009E73}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\nd}{nd}
\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\sym}{sym}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\proj}{\pi}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ip}{\problem{IP}}
\newcommand{\av}{\mathop{\mathrm{avg}}}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\proofline}[1]{%
  \par\nobreak\vspace{-3pt}\noindent{\small\itshape #1}\par}
\newcommand{\proofat}[3]{%
  \proofline{\hyperref[#3]{Proof in #1~\ref*{#2} on page~\pageref*{#3}.}}}
\newcommand{\prooflink}[2]{\proofat{#1}{#2}{#2}}
\newcommand{\altprooflink}[1]{%
  \proofline{\hyperref[#1]{Alternative proof in Appendix~\ref*{#1} on page~\pageref*{#1}.}}}
\begin{document}
\hypersetup{pageanchor=false,pdftitle={Integer Programming in Deterministic 2\string^O(n) Time},
    pdfauthor={Divesh Aggarwal and Aditya Morolia}}

\title{Integer Programming in Deterministic $2^{O(n)}$ Time}
\author{Divesh Aggarwal\\
  National University of Singapore\\
  \texttt{dcsdiva@nus.edu.sg}
  \and
  Aditya Morolia\\
  Centre for Quantum Technologies, Singapore\\
  \texttt{morolia@u.nus.edu}}
\date{December 13, 2026}
\maketitle
\thispagestyle{empty}

\begingroup
\renewcommand{\thepage}{Abstract}
\begin{abstract}
\hypertarget{page.Abstract}{}We give a deterministic algorithm for Integer Programming in $n$ variables
that runs in time $2^{O(n)}$ times a polynomial in the input length.
The same bound holds for finding a point of a rank-$n$ lattice in a
compact convex set given a strong separation oracle and an outer radius.
In particular, we solve the exact Closest Vector Problem in the $\ell_p$
norm for every fixed positive integer $p$ and for $p=\infty$.

After preprocessing, we obtain the following dichotomy. Either we
certify that \emph{every} translate of the set within the lattice span
meets the lattice, or we use discrete Gaussian covariances to find $d$
independent integer-valued linear forms. Enumerating their joint values
reduces the rank by $d$ in each subproblem. To control the total cost
of these subproblems, we adapt the Euclidean metric as in our earlier
work on closest vectors~\cite{AM}.
We build on the recent breakthrough result of Letwin, Reis, and
Rothvoss~\cite{LRR}, who use sampling to find one cheap direction to
stretch. We test each candidate covering certificate by checking one
matrix inequality exactly. If the test keeps failing, the violating
directions are cheap \emph{on average}, so we stretch them together.
\end{abstract}
\clearpage
\endgroup
\thispagestyle{empty}
\thispdfpagelabel{Contents}
{\setcounter{tocdepth}{2}\setlength{\parskip}{2pt}\tableofcontents}
\clearpage
\setcounter{page}{1}
\hypersetup{pageanchor=true}

\section{Introduction}\label{sec:intro}
\input{1_intro}

\section{Preliminaries}\label{sec:geometry}
\input{2_prelims}

\section{Finding a Sublattice with Dense Quotients}\label{sec:gaussian}
\input{3_gaussian}

\Needspace{17\baselineskip}
\section{Finding a Cheap Stretch or Certifying Covering}\label{sec:integration}
\input{5_integration}

\section{Solving Integer Programming}\label{sec:ip}
\input{4_ip}
\input{6_oracle}
\input{7_cvp}

{\small
\bibliographystyle{alpha}
\Needspace{8\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliography{References}
}

\ifdefined\ExtendedVersion
  \Needspace{23\baselineskip}
  \appendix
  \input{a_covering}
  \addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
  \input{b_orders}
  \Needspace{24\baselineskip}
  \input{rational_cvp}
\fi

\end{document}

%% file: Deterministic5 copy/1_intro.tex
In Integer Programming ($\ip$), we are given $A\in\Q^{m\times n}$
and $\vec b\in\Q^m$. We must find $\vec x\in\Z^n$ with
$A\vec x\leq\vec b$ or report that none exists. In the optimization
version we maximize $\inner{\vec c,\vec x}$ over these points for a
given $\vec c\in\Q^n$.

Unbounded Subset Sum ($\problem{USS}$) is a
\hyperref[proof:uss]{special case of $\ip$}. Given positive integers
$a_1,\ldots,a_n$ and a target $t\in\Z_{\geq0}$, all in binary, we seek
multiplicities $\vec x\in\Z_{\geq0}^n$ with $\sum_{i=1}^n a_ix_i=t$.

In the Closest Vector Problem ($\cvp$), given a rank-$n$ lattice basis
$B\in\Q^{m\times n}$ and a target $\vec t\in\Q^m$, we seek a lattice
vector $B\vec x$ minimizing $\norm{B\vec x-\vec t}_p$ over $\vec x\in\Z^n$.
We consider fixed positive integers $p$ and $p=\infty$.
Both \hyperref[proof:ip]{$\ip$} and \hyperref[proof:cvp]{$\cvp$}
reduce to finding a point of a rank-$n$ lattice in a convex set.

For many years, the best time bound for $\ip$ was
$n^{O(n)}$~\cite{Kannan}. Reis and Rothvoss~\cite{RR} gave a randomized
$(\log(2n))^{O(n)}$-time algorithm. Recently, Letwin, Reis, and
Rothvoss~\cite{LRR} gave two randomized $2^{O(n)}$-time algorithms.
Can we achieve this bound deterministically for all three problems?

\subsection{Our Results}\label{sec:results}

We obtain this bound in all three cases. Write $|I|$ for the bit length
of the explicit input $I$.

\begin{theorem}\label[theorem]{thm:ip}
There is a deterministic algorithm that solves $\ip$ in time
$2^{O(n)}\poly(|I|)$.
In the optimization version it finds an optimal solution or reports
infeasibility or unboundedness.
For a bounded rational polytope we may also allow arbitrarily many
continuous auxiliary variables, with $n$ counting only the integer
variables and the objective depending only on them.
\end{theorem}
\proofat{Section}{sec:applications}{proof:ip}

\begin{corollary}\label[corollary]{cor:uss}
We can solve $\problem{USS}$ deterministically in time
$2^{O(n)}\poly(|I|)$, returning the multiplicities in binary or
reporting that no solution exists.
\end{corollary}
\begin{proof}\phantomsection\label{proof:uss}
Write the equality as two inequalities and apply \cref{thm:ip} with
$\vec x\geq\vec 0$ and $\vec c=\vec 0$.
\end{proof}

Our common subroutine takes a compact convex set $P\subseteq\R^m$
given by an outer radius and a \emph{strong separation oracle}.
On input $\vec x\in\Q^m$, the oracle confirms $\vec x\in P$ or
returns $\vec a\in\Q^m$ with
\[
   \inner{\vec a,\vec x}>\sup_{\vec y\in P}\inner{\vec a,\vec y}.
\]
We count bit operations and oracle calls. The length of each reply is
bounded by a fixed polynomial in $|I|$ and the query length. Write $B_2^m$ for the
Euclidean unit ball.

\begin{theorem}\label[theorem]{thm:oracle}
Let $L$ be a rank-$n$ lattice with basis $B_{\mathrm{lat}}\in\Q^{m\times n}$,
and let $P\subseteq R_0 B_2^m$ be a compact convex set (possibly empty
or lower-dimensional) for an integer $R_0\geq1$. Given
$I=(B_{\mathrm{lat}},R_0)$ and a strong separation oracle for $P$, we can determine whether
$P\cap L\ne\emptyset$ and, if so, find a point in the intersection
in deterministic time $2^{O(n)}\poly(|I|)$.
\end{theorem}
\prooflink{Section}{sec:oracle}

\Needspace{10\baselineskip}
For $\cvp$, we use \cref{thm:oracle} to binary search for the smallest
$\ell_p$ ball about $\vec t$ meeting $L$. After clearing denominators,
the $p$th power of its radius is integral for integer $p$, as is the radius
itself for $p=\infty$. The target may lie outside $\spn L$.

\begin{corollary}\label[corollary]{cor:cvp}
For every fixed positive integer $p$ and for $p=\infty$, we can solve
exact $\cvp$ in the $\ell_p$ norm deterministically in time
$2^{O(n)}\poly(|I|)$ for a rational lattice of rank $n$ and a rational
target in any ambient dimension.
\end{corollary}
\proofat{Section}{sec:applications}{proof:cvp}

\ifdefined\ExtendedVersion
For fixed rational $p=a/b\geq1$, \cref{cor:rational-cvp} gives
deterministic time $2^{O(n)}b^{O(m)}\poly(|I|)$ in ambient dimension $m$.
Already in rank one, exact $\cvp_{3/2}$ can decide the sign of a sum
of square roots with integer coefficients (\cref{prop:sqrt-sum}).
\fi

One ingredient may be of independent interest. Given a lattice $L$
of rank $n$ by its rational Gram matrix, we can approximate
$\min_{0\ne L'\subseteq L}(\det L')^{1/\rank L'}$ within a factor
$\sqrt e$ in deterministic time $2^{O(n)}\poly(|I|)$.
In fact, every nonzero quotient of the sublattice we return has
normalized determinant at most $\sqrt e$ times this minimum (\cref{cor:dense}).

\subsection{Prior Work}\label{sec:prior}

\paragraph{Integer Programming and Subspace Flatness.}
Lenstra~\cite{Lenstra} solved $\ip$ in polynomial time for fixed $n$
by branching on an integer-valued linear form with few possible values.
Kannan~\cite[Section~5]{Kannan} fixed several forms at once.

Which forms should we choose? Following Dadush~\cite[Section~7.4]{DadushThesis},
consider the \emph{covering radius} of a convex body $K$ with respect
to a full-rank lattice $L$
\[
 \mu(L,K)=\inf\{t>0:L+tK=\R^n\}
 \ \geq\ \max_E
 \left(\frac{\det(\proj_E L)}{\vol_{\dim E}(\proj_E K)}\right)^{1/\dim E}.
\]
Here $E$ ranges over nonzero subspaces with discrete orthogonal projection
$\proj_E L$. A covering projects to a covering, so $\vol_{\dim E}(\proj_E(tK))
\geq\det(\proj_E L)$.

Kannan and Lov\'asz~\cite{KL88} proved an upper bound within a factor
$n$. The \emph{Subspace Flatness Conjecture}, attributed to them by
Dadush~\cite[Conjecture~7.4.5]{DadushThesis}, asks whether $O(\log(2n))$
suffices. Dadush~\cite[Theorem~7.4.6]{DadushThesis} showed that an
algorithmic version, finding projections with few lattice points per
translate, would yield a randomized $\ip$ algorithm with expected
running time $O(\log(2n))^n$. Reis and Rothvoss~\cite{RR} proved
an $O(\log^3(2n))$ bound and obtained the randomized algorithm above.
For convex integer programming, Dadush~\cite{DadushThesis} achieved
$2^{O(n)}n^n$ time, later matched via approximate integer programming
by Dadush, Eisenbrand, and Rothvoss~\cite{DER25}.

We follow the Gaussian fiber algorithm of~\cite[Sections~2--4]{LRR}
in measuring the cost of branching and stretching. We replace its two
randomized searches by a covariance iteration (\cref{thm:one-scale})
and a search for a covering certificate (\cref{thm:step}).

\paragraph{Exact Closest Vectors.}
Micciancio and Voulgaris~\cite{MV13} solved exact Euclidean $\cvp$
deterministically in $2^{O(n)}$ time using Voronoi cells. Aggarwal,
Dadush, and Stephens-Davidowitz~\cite{ADS} gave a randomized
$2^{n+o(n)}$-time algorithm using discrete Gaussian sampling.

For other norms, Dadush, Peikert, and Vempala~\cite[Theorem~4.6]{DPV}
use an $M$-ellipsoid to list candidate closest vectors. With a
deterministic $M$-ellipsoid construction, Dadush and
Vempala~\cite[Theorem~1.7, arXiv version]{DV13} solve $\cvp$ in
$(2+\gamma)^{O(n)}$ time when the target distance is at most $\gamma$
times the shortest nonzero vector length. We state this bound for a
full-rank lattice with known inner and outer radii of the unit ball
and exact norm comparisons.

Two randomized algorithms avoid this distance promise on full-rank
lattices. For integer $p\geq2$, Kim, Kim, and Lee~\cite[Theorem~1.1]{KKL}
reduce exact $\cvp_p$ to the Euclidean Shortest Vector Problem using
$(Cp)^n\poly(p,|I|)$ oracle calls and $\poly(p,|I|)$ space outside
the oracle, for an absolute $C$. For fixed $1<p<2$, we solve exact
$\cvp_p$ in expected time $2^{O_p(n)}\poly(|I|)$ by randomly rescaling
coordinates and solving Euclidean $\cvp$~\cite[Theorem~4.1]{AM}.
Both bounds are for constant success probability.

\subsection{Technical Overview}\label{sec:overview}

We focus on deciding whether a compact convex set $K$ meets a
rank-$n$ lattice $L$ (\cref{thm:oracle}). We may replace $K$ by
$K\cap\spn L$ and identify $\spn L$ with $\R^n$.
For $L=\Z^n$, we could try each integer value of $x_1$ allowed by $K$
and solve an $(n-1)$-dimensional problem for each. But what if every
coordinate has exponentially many possible values?

Consider a set $K\subseteq\R^2$ in the strip
$1/2\leq x_1-x_2\leq5/2$ (\cref{fig:branch}). Both coordinates
can range over arbitrarily long intervals, yet at an integer point
their difference can only be $1$ or $2$.

Which linear forms can play the role of $x_1-x_2$ for a general
lattice $L=B\Z^n$? We want a form that varies little on $K$ and
takes integer values on $L$. Since
$\inner{\vec y,B\vec z}=\inner{B^\top\vec y,\vec z}$, the second
condition just says that $B^\top\vec y\in\Z^n$. Thus we look for
$\vec y$ in the \emph{dual lattice}
\[
 L^*=\set{\vec y\in\R^n:\inner{\vec y,\vec x}\in\Z
                         \text{ for all }\vec x\in L}=B^{-\top}\Z^n.
\]
Each nonzero $\vec y\in L^*$ gives a family of parallel hyperplanes
$\inner{\vec y,\vec x}=k$, $k\in\Z$, whose union contains $L$.
To \emph{branch} on $\vec y$, we solve the problem separately on each
such hyperplane meeting $K$. We accept if any branch succeeds.

In our example, branching on $(1,-1)$ leaves two one-dimensional
problems. For each $k\in\{1,2\}$, does the interval
$I_k=\set{z\in\R:(z+k,z)\in K}$ contain an integer?

\input{fig_branch}

\paragraph{Why Fix Several Forms at Once?}
If each drop of $d$ in rank gives at most $C^d$ branches for an absolute
constant $C$, then we have at most $C^n$ leaves. Consider the integer
points of the simplex $\{\vec x\in\R^d:\vec x\geq\vec 0,\ \sum_i x_i\leq d\}$.
Every integer linear form with a nonzero $i$th coefficient takes
$d+1$ distinct values on $\vec 0,\vec e_i,\ldots,d\vec e_i$ alone.
Yet the $d$ coordinates \emph{together} take only $\binom{2d}{d}\leq4^d$
distinct values.

How do we enumerate the joint values? In \cref{fig:branch}, fixing
$x_1-x_2=k$ fixes the projection onto $\spn\{(1,-1)\}$ at $(k/2,-k/2)$.
In general, the values of $d$ independent forms determine the projection
onto their span $E$ and conversely. Thus we enumerate
$\vec u\in L_E\cap\proj_E K$, where $L_E=\proj_E L$.

What is left to solve in the branch indexed by $\vec u$?
Choose any $\vec x_{\vec u}\in L$ projecting to $\vec u$. The lattice
points with this projection are exactly $\vec x_{\vec u}+(L\cap E^\perp)$.
Subtracting $\vec u$, we ask whether the section
\[
 K_{\vec u}=\set{\vec z\in E^\perp:\vec u+\vec z\in K}
 \quad\text{meets}\quad
 (\vec x_{\vec u}-\vec u)+(L\cap E^\perp).
\]
We have imposed $d$ independent integer equations in lattice coordinates,
so $L\cap E^\perp$ has rank $n-d$. Thus we list branches using a
\emph{projection} and recurse on a \emph{section}. With an oracle we
may also list some empty sections (\cref{lem:listing}).

\subsubsection{How Much Does It Cost to Branch?}\label{sec:overview-branching}

Is it always better to have fewer branches? Consider
$K=[0,m]\times[0,1]$ and $L=\Z^2$ for a large integer $m$.
Fixing $x_1$ gives $m+1$ unit intervals. Fixing $x_2$ gives just two
intervals, each of length $m$. Yet if we enumerate both coordinates,
either order gives $2(m+1)$ leaves. Counting the children alone
misses how much work remains in each.

An interval of length $a$ contains at most $a+1$ integers, wherever
we place it. Give it weight $a+1$ and give a box the product of its
interval weights. In our example, either split preserves the total
weight $2(m+1)$. How can we extend this rule to arbitrary convex sets?

Integrate a function that is one on the interval and falls off like
a Gaussian outside. The interval contributes $a$ and the two tails
contribute one (\cref{fig:branch}). Following~\cite[Section~2]{LRR},
we use the \emph{Wills functional}~\cite{Wills,Hadwiger}
\begin{equation}\label{eq:wills}
 W(K)=\int_{\R^n}e^{-\pi\dist(\vec z,K)^2}\dd\vec z,
 \qquad f_K(\vec z)=\frac{e^{-\pi\dist(\vec z,K)^2}}{W(K)}
 \quad(K\ne\emptyset),
\end{equation}
where $\dist$ is Euclidean distance and $f_K$ is the corresponding
probability density. Squared distances add on orthogonal products,
so weights multiply, as desired. A single point has weight one.
Thus $W(K)\geq1$ for every nonempty $K$, and we set $W(\emptyset)=0$.

Can we bound the \emph{total weight} $\sum_{\vec u\in L_E}W(K_{\vec u})$
by $C^dW(K)$? If so, assigning a rank-$r$ problem weight $C^rW(K)$
pays for all its children, since their rank is $r-d$.

The difficulty is that even disjoint sections have overlapping
Gaussian tails. Since $\vec u+K_{\vec u}\subseteq K$, its integrand
in \cref{eq:wills} is bounded by that of $K$. In the $d$ directions
of $E$ it has a Gaussian factor $e^{-\pi\norm{\proj_E\vec z-\vec u}^2}$.
To limit the overlap, multiply both integrands by this factor.
The section's integral drops to $2^{-d/2}W(K_{\vec u})$, while the
extra factors multiplying the integrand of $K$ sum pointwise to at
most the Gaussian mass $\rho(L_E)$ by \cref{eq:poisson}.
Thus \cref{lem:branch} with $a=1$ gives
\begin{equation}\label{eq:overview-branch}
 \sum_{\vec u\in L_E}W(K_{\vec u})\leq 2^{d/2}\rho(L_E)W(K),
 \qquad \rho(L_E)=\sum_{\vec u\in L_E}e^{-\pi\norm{\vec u}^2}.
\end{equation}
Whenever $2^{d/2}\rho(L_E)\leq C^d$, we can fix all $d$ projected
coordinates at once, without computing $W(K)$. We adjust the width of
the extra Gaussian in \cref{eq:children} to improve the constant.
In~\cite[Section~3]{LRR},
choosing which of these coordinates to fix requires a separate step.

We still have to pay for the root. Even for our rectangle,
$W(K)=2(m+1)$ is exponential in the bit length of $m$. Using the
outer radius, we shrink $K$ and $L$ together until $W(K)<2$.
This preserves feasibility and gives the root weight at most $2C^n$.
But shrinking $L$ brings its points closer together. How can we find
a projection whose Gaussian mass is still small enough to branch?

\subsubsection{Which Linear Functionals Should We Fix?}

For a single form, it suffices to find a short nonzero dual vector
$\vec y$. Indeed, the hyperplanes $\inner{\vec y,\vec x}=k$ and
$\inner{\vec y,\vec x}=k+1$ are $1/\norm{\vec y}$ apart. Thus for
$E=\spn\{\vec y\}$ the points of $L_E$ are at least this far apart.
If $\norm{\vec y}=O(1)$, then $\rho(L_E)=O(1)$, however many
hyperplanes meet $K$.

What replaces spacing in higher rank? A short vector of $L_E$ contributes
many short multiples to $\rho(L_E)$. More generally, a dense sublattice
of any rank can contribute substantial mass. Write $\det L$ for the
covolume of $L$ in its span and put
\[
 \nd(L)=(\det L)^{1/\rank L},\qquad
 \tau(L)=\min_{0\ne L'\subseteq L}\nd(L').
\]
We set $\tau(0)=\infty$. How large can the mass be if no sublattice
is dense? The covariance iteration we use to find dense sublattices
also bounds the mass (\cref{lem:mass}),
\[
 \rho(L_E)\leq(1+e/\tau(L_E)^2)^{d/2}.
\]
Thus a positive constant lower bound on $\tau(L_E)$ suffices.

How can we recognize this spacing condition in the dual? The forms
fixed by $\proj_E\vec x$ constitute the \emph{primitive}
sublattice\footnote{A primitive sublattice is also sometimes called \emph{saturated}.}
$L'=L_E^*=L^*\cap E$. Here primitive means $L'=L^*\cap\spn L'$.

A small determinant of $L'$ alone does not suffice. For
$L'=\varepsilon\Z\times\varepsilon^{-1}\Z$, we have $\det L'=1$ but
$(0,\varepsilon)\in L_E$. Projecting $L'$ off the first axis reveals
a quotient of spacing $1/\varepsilon$. In general, by duality
(\cref{eq:quotient-duality}),
\[
 \frac{1}{\tau(L_E)}
  =\max_{\substack{L''\subsetneq L'\\L''\ \mathrm{primitive}}}
     \nd(L'/L''),\qquad
 L'/L''=\proj_{(\spn L'')^\perp}L'.
\]
So we want a nonzero primitive $L'\subseteq L^*$ for which
\emph{every} nonzero quotient has bounded normalized determinant.

\paragraph{Finding a Dense Sublattice.}
We replace the randomized search of~\cite[Appendix~A]{LRR} by a
deterministic covariance iteration (\cref{sec:gaussian}). For this
search alone, write $L$ for the dual lattice or one of its quotients.
At scale $b>0$, \cref{thm:one-scale} either certifies $\tau(L)>b/2$
or finds a nonzero primitive $L'\subseteq L$ with $\nd(L'/L'')\leq b$
for every nonzero quotient. This gap suffices for integer programming.
For the sharper $\sqrt e$-approximation in \cref{cor:dense}, we
will need a more precise estimate of the Gaussian mass.

How do we find the dense directions without even knowing their number?
In \cref{fig:covariance}, a Gaussian on the lattice has little variance
vertically. Narrowing it in this direction makes it even less likely to
leave the dense horizontal line. To exploit this effect, for $S\succ0$
and $\vec x\in L$ put
\[
 q_S(\vec x)=\vec x^\top S^{-1}\vec x,\qquad
 \rho_S(L)=\sum_{\vec x\in L}e^{-\pi q_S(\vec x)},\qquad
 \Pr[\vec X=\vec x]=\frac{e^{-\pi q_S(\vec x)}}{\rho_S(L)} .
\]
Let $C_L(S)=2\pi\expect[\vec X\vec X^\top]$. For a continuous Gaussian
with this exponent we would get $S$. On a lattice $C_L(S)\preceq S$,
with much smaller variance possible in sparse directions. To narrow
the Gaussian there, start at $S=2I$ and iterate
\begin{equation}\label{eq:overview-iteration}
                          S\gets C_L(S)^{1/2}.
\end{equation}
Where the lattice looks continuous, this pulls an eigenvalue $\lambda$
of $S$ towards one by replacing it with roughly $\sqrt\lambda$.
In sparse directions the new eigenvalue can be much smaller
(\cref{fig:covariance}).

\input{fig_covariance}

What keeps the Gaussian from collapsing onto the origin? Each exact
update preserves or increases $f(S)=\ln\rho_S(L)-\tr(S)/2$
(\cref{lem:potential-increase}). The initial trace penalty is the
full rank $r$ of $L$, even if the dense sublattice $L_0$ we hope
to find has small rank $k$.

We can start the analysis at \emph{any} smaller width. By monotonicity
(\cref{lem:shift,lem:covariance}), its exact iterates stay below ours,
even if we round upwards (\cref{sec:round}).
Take width one on $\spn L_0$ and let the width on its orthogonal
complement tend to zero. The penalty drops to $k/2$, while Poisson
summation on $L_0$ gives log mass at least $-\ln\det L_0$.
Consequently, on rescaling so that $b=1+\kappa$ for small
$\kappa>0$, a sublattice with
$\nd(L_0)\leq(1-\kappa)/\sqrt e$ keeps the log mass at least $\kappa$.
For \cref{cor:dense}, keeping the nonzero dual terms in the Poisson
sum gives just enough slack to obtain $\sqrt e$ by varying $b$
(\cref{eq:dense-cert}). We take $\kappa=4^{-r-9}$, so the running
time is still $2^{O(r)}\poly(|I|)$.

The first update gives $C_L(2I)^{1/2}\preceq\sqrt2 I$, so monotonicity
makes the exact iterates decrease. We preserve this under rounding.
For integer programming we fix $\kappa=1/16$ and $R=4r+12$.
Since the trace starts at $2r$, within $O(r^2)$ steps the drop
in one step is at most $\kappa^2/(4R)$.
Let $L'=L\cap\spn\set{\vec x\in L:q_S(\vec x)\leq R}$
(\cref{eq:covariance-stop,eq:extract}).
By \cref{eq:tail}, the surviving mass guarantees $L'\ne0$ in the dense case.

Why must \emph{every} quotient of $L'$ be dense? Write $PL'$ for a
rank-$d$ quotient in orthonormal coordinates and $Q=PSP^\top$.
Following~\cite[Section~3.1]{LRRlift}, divide the Gaussian at $\vec x$
by its total mass on $\vec x+PL'$. The resulting function $g$ sums
to one on each coset, so its integral is exactly $\det(PL')$.
It suffices to show that $g$ decays almost as fast as
$e^{-\pi\norm{\vec x}^2}$.

At a fixed point, $C_L(S)=S^2$. This is just the second moment needed
to get Gaussian decay, by bounding the mass of each fiber and applying
the shifted covariance inequality of Regev and Stephens-Davidowitz
(\cref{lem:tilt,eq:mgf}). At an approximate fixed point we lose a small
multiple of $q_Q(\vec x)$ in the exponent (\cref{eq:lift-error}).
This can be huge in a direction where $Q$ is nearly singular.
But the numerator of $g$ already decays as $e^{-\pi q_Q(\vec x)}$,
and the short vectors spanning $PL'$ give a lower bound on its
denominator on \emph{every} coset. Taking a geometric mean of the
two bounds absorbs the error and gives $\nd(PL')\leq1+\kappa$
(\cref{eq:constant}).

This also explains the mass bound we used to choose a projection.
If $\tau(L)>1+\kappa$, the iteration must return zero, so the final
log mass is less than $\kappa$. Comparing with the iteration starting
at $tI$ gives $\ln\rho_{tI}(L)-rt/2<\kappa$ for $0<t\leq1$
(\cref{eq:mass-comparison}). Letting $\kappa$ tend to zero and
rescaling yields \cref{lem:mass}.

\paragraph{Computing the Moments.}
How can we compute $C_L(S)$ when exponentially many points have
appreciable mass? We start with a narrow Gaussian and double its
variance parameter repeatedly. To see why doubling works, consider two
independent discrete Gaussian points in $\vec u+L$.
Their half-sum and
half-difference lie in
$\vec u+\vec h+L$ and $\vec h+L$ for the same $\vec h\in\tfrac12 L$.
Conditioned on these cosets, they are independent discrete Gaussians
with half the variance parameter by the parallelogram identity.
To recover the original second moment, add the two conditional second
moments and average over $\vec h\bmod L$ with weights proportional to
the products of the two coset masses (\cref{lem:duplication,lem:moments}).
At the narrowest scale we keep just one closest point per parity class
in each coset. The midpoint bound (\cref{lem:midpoint}) makes the
contribution of all omitted points negligible.

This algorithm may be of independent interest. Given a rational Gram
matrix and a shift $\vec u$ with rational lattice coordinates, we obtain
the log mass of $\vec u+L$ and of all its cosets modulo $2L$ to additive
error $2^{-p}$ in total time $2^{O(r)}\poly(|I|+p)$.

What if the search in the dual of our original lattice finds nothing?

\subsubsection{Changing the Metric at Different Scales}

Recall our rectangle $[0,m]\times[0,1]$. Shrinking it and $\Z^2$
by a factor of $2m$ brings its weight below two, but the dual becomes
$2m\Z^2$. For large $m$ our search at a fixed scale finds nothing.
Fortunately, each side still spans at least one lattice spacing, so
every translate meets the lattice. Can we certify this for $K$ and $L$
and accept without branching?

If certification fails, we change the metric. In~\cite[Section~4]{AM}
we use a candidate for $\cvp_p$ to sample a diagonal metric in which
to look for a closer vector. Here,
following~\cite[Section~1.2]{LRR}, we stretch $K$ and $L$ together
to move lattice layers farther apart. This can make branching cheaper
in \cref{eq:overview-branch}, but also increases $W(K)$. Which
directions can we afford to stretch?

For an interval of length $a$, the rate of change of its log weight is
\[
 \left.\frac{\dd}{\dd s}\ln(1+e^s a)\right|_{s=0}=\frac{a}{1+a}.
\]
Thus a short interval is cheap to stretch. For a box we can argue
coordinate by coordinate. What replaces $a/(1+a)$ for a general convex set?

Put $p_K(\vec z)=\argmin_{\vec x\in K}\norm{\vec z-\vec x}$ and
draw $\vec Z\sim f_K$. The answer is the matrix
\begin{equation}\label{eq:overview-M}
 M=I-2\pi\expect[(\vec Z-p_K(\vec Z))(\vec Z-p_K(\vec Z))^\top]
   =\expect[Dp_K(\vec Z)].
\end{equation}
For an interval, the nearest-point projection has derivative one
inside and zero outside, almost everywhere. Thus
$\expect[p_K'(\vec Z)]=\Pr[\vec Z\in K]=a/(1+a)$.
In general, by~\cite[Section~4.4]{LRR} (\cref{lem:wills-derivative}),
the derivative of $\ln W(e^{sH}K)$ at zero is $\tr(HM)$ for symmetric
$H$. Stretching along a unit vector $\vec v$ costs $\vec v^\top M\vec v$,
the mean response of the nearest point in direction $\vec v$ when
we move $\vec Z$ in that direction. If $H$ is an average of matrices
$\vec v\vec v^\top$ for unit vectors $\vec v$, then $\tr(HM)$ is the
average cost of these directions.

\paragraph{How Thick Must Each Projection Be?}\label{sec:scales}

Let $L=a^{-1}\Z\times c^{-1}\Z$ with $c$ much larger than $a$.
For every translate of an axis-parallel rectangle to meet $L$, we
need width $1/a$ horizontally but only $1/c$ vertically. As we raise
the length bound on vectors of $L^*=a\Z\times c\Z$, we see the
horizontal axis long before the whole plane. Once we have matched the
horizontal coordinate, a vertical interval of length $1/c$ suffices.

In general we use normalized determinants in place of lengths.
At scale $b_j=B\,64^j$ we keep the directions already found and repeatedly
apply \cref{thm:one-scale} to the remaining quotient of $L^*$. Write
$L_j$ for the resulting primitive sublattice and $E_j=\spn L_j$.
For a sufficiently large absolute constant $B$ and a suitable $J$,
\cref{lem:flag} gives
\[
 E_0\subseteq\cdots\subseteq E_J=\R^n,\qquad
 \tau(L^*/L_j)>b_j/2,\qquad \tau(L_j^*)\geq1/b_j.
\]
If $E_0\ne0$, the second bound lets us branch on $L_0^*=\proj_{E_0}L$.
Otherwise, each time $E_j$ grows, we seek a certificate that $\proj_{E_j}K$
is sufficiently thick. The first bound lets us demand less thickness at
later scales. If every search succeeds, every translate of $K$ meets $L$
(\cref{thm:covering}).

If the search at scale $j$ fails, it must give us a stretch on $E_j$.
Larger $j$ may require more stretching before we can branch
(\cref{eq:path-stretch}), so we demand a lower cost per unit of stretch,
\[
 H\succeq0,\qquad\tr H=1,\qquad\operatorname{im}H\subseteq E_j,\qquad
 \tr(HM)\leq 3/(8j^2).
\]
We then restart in the new metric (\cref{alg:ip}).

\subsubsection{How Do We Find a Cheap Stretch?}

One could estimate $M$ by sampling, as
in~\cite[Sections~4.4--4.5 and~5.6]{LRR}. Our main technical
contribution is a deterministic search that either certifies thickness
or finds a cheap stretch without estimating $M$ (\cref{thm:step}).
The idea is to test how much a point in the projection can move in
each direction. If we keep failing to find a certificate, the directions
in which the tests failed are cheap \emph{on average}.

How can two points certify that an interval is long? Choose $b_-$
and $b_+$ in the interval. For a random sign $\sigma$ of mean $x$,
the mean of $b_\sigma$ moves at rate $(b_+-b_-)/2$ as we increase
$x$. In higher dimensions we want to bias the signs in \emph{any}
direction and see the mean move in that direction.

For this overview identify $E_j$ with $\R^d$ in orthonormal coordinates.
Choose a point $\vec b_{\vec s}\in\proj_{E_j}K$ for each
$\vec s\in\{-1,1\}^d$. For independent signs $\sigma_i$ of means
$x_i$, the expected point is the multilinear interpolation
\[
 f_b(\vec x)=\expect[\vec b_{\vec\sigma}]
 =\sum_{\vec s}\vec b_{\vec s}\prod_{i=1}^d\frac{1+s_i x_i}{2}.
\]
By convexity, $f_b$ maps the cube into the projection (\cref{fig:sign}).

Suppose we want to move $f_b(\vec x)$ in direction $\vec v$.
Changing the biases at velocity $\vec v$ moves the point at
velocity $Df_b(\vec x)\vec v$. Can we make the error
$\vec v-Df_b(\vec x)\vec v$ shorter than $\vec v$? For covering,
it suffices that this happen in mean square.

Take independent biases $\xi_i$ with density proportional to
$(1-4t^2)^2$ on $[-1/2,1/2]$. We will see why we use this density
in \cref{sec:overview-covering}. We call $b$ a \emph{sign certificate}
at scale $j$ if, for $\eta=\eta_j=1/(256j^4)$,
\begin{equation}\label{eq:overview-cert}
 \expect\norm{\vec v-Df_b(\vec\xi)\vec v}^2
 \leq (1-\eta)^2\norm{\vec v}^2
 \qquad\text{for every }\vec v\in\R^d .
\end{equation}
How do we check this without sampling? The squared error has degree
at most two in each bias. By independence, only the first two moments
of each bias matter.
The values $-1/4$ and $1/7$ with weights $4/11$ and $7/11$ have the
same mean $0$ and variance $1/28$ as $\xi_i$. Summing over all $2^d$
choices gives a single rational matrix inequality for a rational table
(\cref{eq:cert,sec:search}).

For example, $\vec b_{\vec s}=\vec a+\eta\vec s$ gives $Df_b=\eta I$
and equality in \cref{eq:overview-cert}. Since
$\expect Df_b(\vec\xi)=Df_b(\vec 0)$, every certificate satisfies
$\inner{\vec v,Df_b(\vec 0)\vec v}\geq\eta\norm{\vec v}^2$.
In one dimension the derivative is $(b_+-b_-)/2$, so an interval
admits a certificate exactly when its length is at least $2\eta$.
Why test \emph{every} direction? Take
$\vec b_{\vec s}=(1/2+(s_1+s_2)/4)(1,1)$. Both coordinate directions
pass, yet $f_b$ only traces the diagonal segment from $(0,0)$ to $(1,1)$.
In direction $(1,-1)$ the point never moves.

\input{fig_sign}

\paragraph{Why Not Just Test the Whole Space Once?}
Return to $L=a^{-1}\Z\times c^{-1}\Z$. Fix $a>B$ and let $k$ be
the first index with $b_k\geq2a$. For $c>b_k$, \cref{lem:flag}
forces $E_k$ to be the horizontal axis. The dual vector of length
$a$ rules out $E_k=0$, and any vertical component would give a
quotient of spacing at least $c$. The same quotient bound makes
the first index $j$ with $E_j=\R^2$ arbitrarily large as $c$ grows.

Choose $c$ so large that $2\eta_j<1/a$. The square of side $2\eta_j$
centered at $(1/(2a),0)$ misses $L$, yet its corners give a certificate
on the plane. The horizontal axis appears by scale $k$, so the earlier
test requires length at least $2\eta_k>2\eta_j$ and catches the problem.

Why not use the earlier threshold everywhere? Consider instead a
rectangle of height $1/c$, which already spans a full vertical spacing.
The vertical diagonal entry of $Df_b(\vec 0)$ is at most half the
height. To reach $\eta_k$ we would have to stretch vertically by a
factor of at least $2c\eta_k$. A constant bound on the cost per unit
of log stretch would then give a bound growing with $\log c$.

\paragraph{A Table That We Never Compute.}
We search for a certificate by correcting one failed direction at a
time. To analyze the search, imagine a table for which the error
contracts most in the directions that are expensive to stretch.
What should such a table look like? For a unit vector $\vec v$,
the left side of \cref{eq:overview-cert} is
\[
 1-2\inner{\vec v,Df_b(\vec 0)\vec v}
   +\expect\norm{Df_b(\vec\xi)\vec v}^2 .
\]
We want the middle term to save an amount proportional to
$\vec v^\top M\vec v$ while keeping the last term small.

Recall that $\vec v^\top M\vec v$ measures how much the nearest point
moves when we move $\vec Z$ along $\vec v$. This suggests using
the signs to choose the direction in which to move $\vec Z$.

First take $E_j=\R^n$. Draw $\vec Z_0\sim f_K$ and an independent
standard Gaussian velocity $\vec V_0$. For each sign vector, take
the conditional mean of $p_K(\vec Z_0+h\vec V_0)$ given the signs
of $\vec V_0$. A formal first-order expansion suggests
\[
\begin{aligned}
 Df_b(\vec 0)
 &=\expect[p_K(\vec Z_0+h\vec V_0)\operatorname{sign}(\vec V_0)^\top]\\
 &\approx h\expect[Dp_K(\vec Z_0)]
          \expect[\vec V_0\operatorname{sign}(\vec V_0)^\top]
 =\sqrt{2/\pi}\,hM .
\end{aligned}
\]
But projection need not be smooth, and even for small constant $h$
the displacement has typical length $h\sqrt n$. We need a
dimension-independent error bound.

We therefore pull the point towards $K$ whenever it is outside
(\cref{fig:metric}), setting
\[
 \dot{\vec Z}_t=\vec V_t,\qquad
 \dot{\vec V}_t=-2\pi(\vec Z_t-p_K(\vec Z_t)),
 \qquad
 \vec b^\circ_{\vec s}=\expect[p_K(\vec Z_h)\mid
                     \operatorname{sign}(\vec V_0)=\vec s].
\]
\input{fig_metric}

By \cref{lem:flow}, $(\vec Z_h,\vec V_h)$ has the same law as
$(\vec Z_0,\vec V_0)$. Conditioning on the \emph{final} signs would
therefore give a constant table! The initial signs retain information
about the motion, since $D_{\vec V_0}\vec Z_h=hI+O(h^3)$.

Gaussian integration by parts (\cref{lem:gaussian-sign}) lets us
differentiate the projection at the \emph{endpoint}. It replaces
each sign by a Lipschitz function of the initial velocity coordinate.
Replacing the initial velocity by the final one in this function
costs $O(h)$ in root mean square per coordinate. Now $\vec V_h$ is
independent of $\vec Z_h$, where the mean projection derivative is $M$.

Thus \cref{lem:witness} gives $Df_{b^\circ}(\vec 0)=\sqrt{2/\pi}\,hM+O(h^2)$
in operator norm and a derivative bound of $O(h)$ throughout the half
cube. For general $E_j$, replace $M$ by $\proj_{E_j}M|_{E_j}$. We take
$h=1/(32j^2)$ so that $\eta_j=4h^2$.

\paragraph{Averaging the Failed Directions.}
We start with a constant table. It fails in every direction, however
large $K$ is. A single failure tells us nothing about the cost of
stretching. What can we learn from \emph{many} failures?

Suppose $b_t$ fails in a unit direction $\vec v_t$. For this direction
the mean squared error in \cref{eq:overview-cert} is a convex quadratic
in the table entries. We take a short step down its gradient and
approximately project the entries back onto $\proj_{E_j}K$
(\cref{lem:optimization}).

Why does this help? Let $\ell_t(u)$ be the first-order decrease in error
from $b_t$ towards $u$, scaled so that $\norm{\nabla\ell_t}\leq1$
in the root mean square norm on tables (\cref{eq:table-derivative}).
By convexity, $\ell_t(u)$ is positive for every certificate
(\cref{eq:table-slack}). The step brings us closer to any table $u$
for which $\ell_t(u)$ is large.
If all $T=O((dW(K)/\eta_j)^2)$ tests fail, summing the changes in
squared distance gives
$\frac1T\sum_{t=1}^T\ell_t(u)\leq h^2$ for \emph{every} table $u$
in the projection, even with approximate projections (\cref{eq:comparison-table}).

This applies to $b^\circ$ even if it fails the test.
Expanding the squared error using \cref{lem:witness,eq:table-slack} gives
\[
 \ell_t(b^\circ)\geq\sqrt{2/\pi}\,h\vec v_t^\top M\vec v_t-O(h^2).
\]
Since $\eta_j=4h^2$, averaging gives
\[
 H=\frac1T\sum_{t=1}^T\vec v_t\vec v_t^\top,\qquad
 \tr(HM)=\frac1T\sum_{t=1}^T\vec v_t^\top M\vec v_t=O(h).
\]
Thus we can stretch in all the tested directions at once
(\cref{thm:step,lem:finite-stretch}). What if we find a certificate
at every required scale?

\subsubsection{Why Do Sign Certificates Imply Covering?}\label{sec:overview-covering}

We want to write any target as a lattice vector plus a point of $K$.
We match its projections onto $E_1,E_2,\ldots$ in turn. Once we have
matched $E_{j-1}$, we need only match $F=E_j\cap E_{j-1}^\perp$.

Why did we test all of $E_j$ instead of just $F$? Recall the diagonal segment
from $(0,0)$ to $(1,1)$. Each coordinate projection covers the line
modulo $\Z$, yet the segment misses $(0,1/2)$ modulo $\Z^2$.
Fixing the first coordinate determines the second.

To keep earlier coordinates fixed, we need a \emph{section} of
$\proj_{E_j}K$ parallel to $F$. The smoothing lemma
of~\cite[Lemma~4.3]{LRR} (\cref{lem:smoothing}) gives such a section
through the mean of a suitable random point.

\paragraph{From a Table to a Distribution.}
Take $\vec X=f_b(\vec\xi)$ and $A=Df_b(\vec\xi)$ as in
\cref{eq:overview-cert}. By multilinearity $\expect\vec X=f_b(\vec 0)$,
an interior point since $Df_b(\vec 0)$ is invertible.
Differentiating $\psi(f_b(\vec\xi))$ along $\vec v$ and integrating
by parts against the density $\varphi$ of each bias gives
\[
 \expect\inner{A\vec v,\nabla\psi(\vec X)}
 =\expect[\psi(\vec X)\inner{\vec v,\vec g}],
 \qquad g_i=-\varphi'(\xi_i)/\varphi(\xi_i).
\]
This is why we chose a density vanishing quadratically at the endpoints.
There is no boundary term and $\expect g_i^2=40$. Thus we control the
derivative along $A\vec v$, while \cref{eq:overview-cert} guarantees
that the remaining direction $(I-A)\vec v$ is shorter in mean square.
We can now apply \cref{lem:smoothing}.

\paragraph{Covering One Block at a Time.}
The lattice in $F$ is $\proj_F(L\cap E_{j-1}^\perp)$. Its dual
$L_j/L_{j-1}$ satisfies $\tau(L_j/L_{j-1})>b_{j-1}/2$ by
\cref{eq:block-scale}. The smoothing lemma gives
covering in $F$ by the section through the mean of $\vec X$, centered
and dilated by $O(1/(b_{j-1}\eta_j^{3/2}))$. Both the lattice vector and
the correction from the centered section lift to vectors perpendicular
to $E_{j-1}$ (\cref{eq:cover-block}). Thus the earlier coordinates
stay fixed.

The centers are independent of the target. By convexity, adding
the corrections costs just the sum of the dilation factors, up to
a fixed translation. Hence \cref{thm:covering} gives
\[
 \mu(L,K)\leq\sum_{j:E_j\ne E_{j-1}}\frac{24}{b_{j-1}\eta_j^{3/2}}
       \leq\frac{24\cdot2^{12}}B\sum_{j\geq1}\frac{j^6}{64^{j-1}}<1
\]
for $B=2^{18}$ (\cref{eq:scale-cover}). The exponential increase in the scales
pays for the polynomial loss in the quality of the certificates.
Thus the algorithm can accept. But what prevents it from stretching
and restarting indefinitely?

\subsubsection{Bounding the Running Time}

Each branch lowers the rank. Each restart lowers the determinant of
the dual lattice. How far can this determinant fall before we must
branch or accept?

\paragraph{Paying for the Stretches.}
For a cheap stretch at index $j$ we apply $(I-qH)^{-1/2}$ to both
$K$ and $L$ and restart, with $q$ of order $1/J^2$. Put $s=q/2$.
Including rounding, $\ln\det L^*$ drops by at least $s$ and $\ln W(K)$
increases by at most $2s/(5j^2)$ (\cref{lem:finite-stretch,eq:stretch}).
The initial log determinant can be of order $nJ$. Spending it all at
the first few scales would cost too much.

How much can we spend at the first $j$ scales? Following~\cite[Section~2.7]{LRR},
track a dual sublattice $L'$, initially zero, from the first stretch
through the last. Just before a stretch, $E_0=0$ gives
$\tau(L^*)>B/2$. Dual lengths shrink by a factor less than two, so
$\tau(L^*)>B/4$ just afterwards. Measure lengths in units of $B/4$.
Then the rescaled determinant $\Phi(L')=(4/B)^{\rank L'}\det L'$
is at least one after each stretch.

Before each stretch at index $i\leq j$, replace $L'$ by the primitive
closure of $L'+L_i$. Adding $k$ dimensions multiplies $\Phi$ by at
most $(4b_j/B)^k$ (\cref{eq:det-potential}). The stretch now acts
in $\spn L'$, decreasing $\ln\Phi$ by at least $s$. Other stretches
and outward rounding cannot increase it. Nor can projecting $L'$
through all intervening layer restrictions at once, since the kernel
has rescaled determinant at least one (\cref{lem:det-projection}).
Projection cannot increase the \emph{codimension} either, so we add
at most $n$ dimensions in all. Thus the total stretch up to index $j$
is at most $n\ln(4b_j/B)$ (\cref{eq:path-stretch}).

Taking $j=J$ bounds the number of stretches on a path by $O(nJ^3)$
since $s=\Theta(1/J^2)$. For outer radius $R_0$ in lattice coordinates,
$J=O(\log(2nR_0))$ (\cref{sec:grouping}).

What do these stretches cost? Let $D$ be the sum of $2s/(5j^2)$ over
all stretches on the path to a given node, where $j$ is the index of
each stretch. The indices $2^k\leq j<2^{k+1}$ account for $O(n2^k)$
stretch at cost $O(2^{-2k})$ per unit. Summing over $k$ gives $D=O(n)$.

Return to the weight in \cref{sec:overview-branching}. Give a rank-$r$
node weight $e^{-D}C^rW(K)$ on entry. The factor $e^{-D}$ pays for
stretches and $C^r$ for branching (\cref{eq:children}). Thus the total
weight at each depth is at most $2C^n$. Since $D=O(n)$, even
$\sum_K W(K)^c\leq(\sum_K W(K))^c=2^{O(n)}$ for any constant $c\geq1$
(\cref{eq:budget}). This pays for the polynomial dependence on $W(K)$
in \cref{thm:step}.

\paragraph{Finding the Children with a Separation Oracle.}
It remains to list the branches in the time their weight allows.
Our oracle acts on $K$, while we need the lattice points of $\proj_E K$.
In positive dimension \cref{lem:inner-layer} either certifies emptiness,
restricts us to a single lattice layer, or gives a relative inner ball.
In the last case we use the same lemma to minimize the squared
distance from $\proj_E K$ to a grid cell up to additive error.
If the threshold on the squared distance is sufficiently above the minimum,
the sublevel set contains a ball. We dilate it until the integer
points in the ball cannot lie in one layer (\cref{lem:optimization}).
We visit the nearby cells and list lattice points in their circumscribed
balls by the algorithm of Dadush, Peikert, and Vempala~\cite[Proposition~4.1]{DPV}
(\cref{thm:enumerate}). There are $2^{O(d)}W(K)$ such cells and at
most $2^{O(d)}$ lattice points per ball. Extra candidates give empty
sections, each discarded in polynomial time (\cref{lem:listing}).
Thus the work at each depth is $2^{O(n)}\poly(|I|)$, and the depth
is polynomial.

Covering certifies existence. Binary search on each coordinate
recovers a point (\cref{sec:oracle}). For $\ip$, a box of polynomial
encoding length preserves feasibility and any finite optimum
(\cref{lem:ip-box}). We test unboundedness separately by linear
programming. For $\cvp$, we search over distance thresholds. This
gives \cref{thm:ip,cor:cvp} (\cref{sec:applications}).

\Needspace{9\baselineskip}
\paragraph{AI Use and Acknowledgements.}
The authors have been working towards $\ip$ for 2 years now. Since the
last 6 months, ChatGPT 5.6, 6, 6.1 and 6.3 have contributed towards
our ideas and understanding. This work builds upon the recent breakthrough
results of Letwin, Reis and Rothvoss~\cite{LRR}; and came together through
many conversations with Astra 6.3 based on our prior ideas. ChatGPT
Astra 6.3 was also heavily used to write this manuscript, and the
authors are working towards a human-written version of this result.
The authors would like to thank Daniel Dadush and Brayden Letwin for
helpful and delightful discussions.

%% file: Deterministic5 copy/fig_branch.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\begin{scope}[x=.66cm,y=.66cm]
\filldraw[fill=figblue!10,draw=figblue!60]
   (.95,.45)--(1.95,-.55)--(5.55,3.05)--(4.55,4.05)--cycle;
\draw[->,gray!75] (-.35,0)--(6.35,0) node[right,black] {$x_1$};
\draw[->,gray!75] (0,-1.55)--(0,4.55) node[above,black] {$x_2$};
\draw[thick] (-.55,.55)--(1.65,-1.65) node[right] {$E$};
\draw[densely dashed,figblue] (.5,-.5)--(1.2,.2);
\draw[densely dashed,figorange] (1,-1)--(1.7,-.3);
\draw[very thick,figblue] (1.2,.2)--(4.8,3.8);
\draw[very thick,figorange] (1.7,-.3)--(5.3,3.3);
\foreach \i in {0,...,6}{\foreach \j in {-1,...,4}{
  \fill[black!40] (\i,\j) circle (1.12pt);
}}
\foreach \i in {2,...,4}{\fill[figblue] (\i,\i-1) circle (2pt);}
\foreach \i in {2,...,5}{\fill[figorange] (\i,\i-2) circle (2pt);}
\draw[figblue,thick,fill=white] (.5,-.5) circle (2pt);
\draw[figorange,thick,fill=white] (1,-1) circle (2pt);
\draw[figblue] (2.75,1.75)--(1.8,2.7) node[above left=-1pt,fill=white,inner sep=1pt] {$k=1$};
\draw[figorange] (4.6,2.6)--(5.55,1.65) node[below right=-1pt,fill=white,inner sep=1pt] {$k=2$};
\node[figblue,fill=white,inner sep=1pt] at (5.47,4.02) {$K$};
\end{scope}
\begin{scope}[xshift=6.3cm,x=.82cm]
\foreach \branchvalue/\rowoffset/\col in {1/1.7/figblue,2/0/figorange}{
  \begin{scope}[yshift=\rowoffset cm]
    \draw[gray!75,->] (-.55,0)--(4.6,0) node[right,black] {$z$};
    \draw[\col,line width=1.5pt] ({.7-\branchvalue/2},0)--({4.3-\branchvalue/2},0);
    \foreach \i in {0,...,4}{
      \fill[black!40] (\i,0) circle (1.15pt);
      \node[below=1pt,font=\footnotesize] at (\i,0) {$\i$};
    }
    \foreach \i in {1,...,3}{\fill[\col] (\i,0) circle (2pt);}
    \node[\col,above=3pt] at (2,0) {$I_{\branchvalue}$};
  \end{scope}
}
\fill[figorange] (0,0) circle (2pt);
\end{scope}
\begin{scope}[shift={(12.15,.62)}]
\fill[figblue!15] (-.25,0) -- plot[domain=-.25:1,samples=50] (\x,{exp(-3.14159*(\x-1)^2)}) -- (3,1) -- plot[domain=3:4.25,samples=50] (\x,{exp(-3.14159*(\x-3)^2)}) -- (4.25,0) -- cycle;
\draw[gray!70,->] (-.4,0)--(4.5,0);
\draw[figblue,thick] plot[domain=-.25:1,samples=50](\x,{exp(-3.14159*(\x-1)^2)}) -- (3,1) -- plot[domain=3:4.25,samples=50](\x,{exp(-3.14159*(\x-3)^2)});
\draw[figblue,very thick] (1,0)--(3,0);
\draw[densely dashed,gray] (1,0)--(1,1) (3,0)--(3,1);
\node[above] at (2,1) {$e^{-\pi\dist(z,[0,a])^2}$};
\node[below] at (1,0) {$0$};
\node[below] at (3,0) {$a$};
\node at (2,-.7) {$W([0,a])=1+a$};
\end{scope}
\end{tikzpicture}
\caption{\emph{Left.} The dual vector $(1,-1)$ spans $E$.
The two sections $x_1-x_2=k$ project to the hollow dots on $E$.
\emph{Middle.} Each integer $z\in I_k$ gives a lattice point $(z+k,z)$ in $K$.
\emph{Right.} The two Gaussian tails contribute one to the weight of
$[0,a]$ (\cref{eq:wills}).}
\label{fig:branch}
\end{figure}

%% file: Deterministic5 copy/fig_covariance.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=.85cm,y=.85cm,>=Latex]
\foreach \x/\a/\b/\col/\lab in {0/1.414/1.414/figblue/{S_0=2I},4.4/1.189/.553/figorange/{S_1},8.8/1.09/.025/figgreen/{S_2}}{
\begin{scope}[shift={(\x,0)}]
\foreach \i in {-4,...,4}{\foreach \j in {-1,0,1}{\fill[gray!65] (.5*\i,2*\j) circle (1.1pt);}}
\draw[\col,thick,fill=\col!12,fill opacity=.55] (0,0) ellipse ({\a} and {\b});
\node at (0,-2.35) {$\lab$};
\end{scope}}
\draw[->,thick,gray] (2.05,0)--(2.35,0);
\draw[->,thick,gray] (6.45,0)--(6.75,0);
\end{tikzpicture}
\caption{Covariance iteration on $L=\tfrac12\Z\times2\Z$. The ellipsoids $\{\vec x:\vec x^\top S_i^{-1}\vec x\leq1\}$ flatten rapidly onto the dense horizontal subspace (the final vertical radius is exaggerated for visibility).}
\label{fig:covariance}
\end{figure}

%% file: Deterministic5 copy/fig_sign.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
\draw[gray!90,thick] (0,0) rectangle (2.4,2.4);
\draw[figorange!75!black,dashed,fill=figorange!7] (.6,.6) rectangle (1.8,1.8);
\foreach \x/\y/\lab/\pos in {0/0/{(-1,-1)}/below left,2.4/0/{(1,-1)}/below right,0/2.4/{(-1,1)}/above left,2.4/2.4/{(1,1)}/above right}{\fill (\x,\y) circle (1.5pt) node[\pos] {$\lab$};}
\fill[figorange] (.9,1.05) circle (2pt) node[above right] {$\vec\xi$};
\draw[->,thick] (3.0,1.2)--(4.2,1.2) node[midway,above] {$f_b$};
\begin{scope}[shift={(5.0,-.2)},x=1.22cm,y=1.22cm]
\filldraw[fill=figblue!10,draw=figblue,thick] (-.15,.4)--(.2,2.1)--(1.85,2.7)--(3.45,2.1)--(3.85,.95)--(2.6,-.25)--(.65,-.1)--cycle;
\coordinate (a) at (.854,.626);
\coordinate (b) at (2.724,.762);
\coordinate (c) at (1.296,1.884);
\coordinate (d) at (2.826,1.578);
\draw[figblue,thick] (a)--(b)--(d)--(c)--cycle;
\foreach \p/\lab/\pos in {a/{\vec b_{--}}/below,b/{\vec b_{+-}}/below,c/{\vec b_{-+}}/above,d/{\vec b_{++}}/above}{\fill[figblue] (\p) circle (1.8pt) node[\pos] {$\lab$};}
\coordinate (o) at (1.69284375,1.154859375);
\fill[figorange] (o) circle (2pt) node[below=0.5pt] {$f_b(\vec\xi)$};
\draw[figorange,->,thick] (o)--++(.860625,-.0286875);
\draw[figorange,->,thick] (o)--++(.15725,.546125);
\node at (1.925,-.55) {$\proj_E K$};
\end{scope}
\end{tikzpicture}
\caption{A sign table for $d=2$. The orange arrows show how $f_b(\vec\xi)$ moves as we vary each bias, i.e., the columns of $Df_b(\vec\xi)$. The test averages the squared error over biases in the dashed square.}
\label{fig:sign}
\end{figure}

%% file: Deterministic5 copy/fig_metric.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\foreach \offset/\spacing/\legend in {0/.4/{K,\;L},4.75/.78/{SK,\;SL}}{
  \begin{scope}[xshift=\offset cm]
    \filldraw[fill=figblue!12,draw=figblue,thick]
       (.27,{-0.34*\spacing}) rectangle (2.93,{0.34*\spacing});
    \foreach \i in {0,...,6}{
      \foreach \j in {-2,...,2}{
        \fill[black!50] ({3.2*\i/6},{\spacing*\j}) circle (1.25pt);
      }
    }
    \foreach \i in {1,...,5}
      \fill[figorange] ({3.2*\i/6},0) circle (1.75pt);
    \node at (1.6,-1.98) {$\legend$};
  \end{scope}
}
\draw[->,thick] (3.44,0)--(4.51,0) node[midway,above] {$S$};
\draw[black!22] (8.62,-2.18)--(8.62,1.89);
\begin{scope}[xshift=9.16cm]
  \filldraw[fill=figblue!12,draw=figblue,thick]
    (.06,-.84)--(.75,-.23)--(3.93,-.23)--(4.66,-1.04)
    --(3.06,-1.8)--(1.03,-1.63)--cycle;
  \node[figblue] at (1.08,-1.02) {$K$};
  \coordinate (start) at (.67,.76);
  \coordinate (end) at (3.15,1.04);
  \coordinate (proj) at (3.15,-.23);
  \draw[figorange,very thick,-{Latex[length=2.1mm]}]
     (start) .. controls (1.33,1.25) and (2.3,1.38) .. (end);
  \draw[figgreen,densely dashed,thick] (end)--(proj);
  \draw[figgreen] (3.15,-.02)--(2.94,-.02)--(2.94,-.23);
  \fill (start) circle (1.65pt) node[above left] {$\vec Z_0$};
  \fill (end) circle (1.65pt) node[above right] {$\vec Z_h$};
  \fill[figgreen] (proj) circle (1.8pt) node[below=4pt,black] {$p_K(\vec Z_h)$};
\end{scope}
\end{tikzpicture}
\caption{\emph{Left.} Stretching $K$ and $L$ vertically by the same
factor moves the lattice layers farther apart while keeping the
orange points feasible.
\emph{Right.} We project $\vec Z_h$ onto $K$ and average separately
for each choice of signs of the initial velocity. Both the stretch
and the curvature of the trajectory are exaggerated for visibility.}
\label{fig:metric}
\end{figure}

%% file: Deterministic5 copy/2_prelims.tex
\subsection{Notation and Model of Computation}\label{sec:notation}
We use the Euclidean norm $\norm{\cdot}$ with unit ball $B_2^r$,
natural logarithm $\ln$ and base-two logarithm $\log$. Write $A^*$
for the adjoint, $\tr A$ for the trace, and $\norm A_{\op},\norm A_F$
for the operator and Frobenius norms. For self-adjoint maps,
$A\preceq B$ means that $B-A$ is positive semidefinite. For $A\succeq0$,
$A^{1/2}$ denotes its positive semidefinite square root.

A \emph{bounded rational formulation} describes a set as a projection
of a bounded rational polytope given by inequalities.
In \emph{rational metric coordinates} we store a rational Gram matrix
$G$ and compute inner products as $\vec x^\top G\vec y$. For instance,
we can work in a lattice basis $B$ given only $G=B^\top B$, even
when $B$ is irrational.

We write $\proj_V$ for orthogonal projection onto $V$ and take all lattice
duals and determinants in the respective spans. For a nonzero lattice $L$ put
\[
 L^*=\set{\vec y\in\spn L:\inner{\vec y,\vec x}\in\Z
                  \text{ for all }\vec x\in L},\qquad
 \nd(L)=(\det L)^{1/\rank L},\qquad
 \tau(L)=\min_{0\neq L'\subseteq L}\nd(L').
\]
Here $\det L$ is the volume of a fundamental cell. We take
$0^*=0$, $\det(0)=1$ and $\tau(0)=\infty$. The minimum exists rank by rank.
Indeed, the exterior products of $k$ lattice vectors belong to a
lattice and their lengths are the corresponding $k$-volumes.

For $L'\subseteq L$, we use the conventions
\[
 L'\text{ primitive in }L\ \Longleftrightarrow\ L'=L\cap\spn L',
 \qquad L/L'=\proj_{(\spn L')^\perp}L \quad (L'\text{ primitive}).
\]
We call $L\cap\spn L'$ the \emph{primitive closure} of $L'$ in $L$.
For primitive $L'$, extending a basis of $L'$ to one of $L$ and taking
the dual basis gives
\[
 \det L=\det L'\det(L/L'),\qquad
 (L/L')^*=L^*\cap(\spn L')^\perp,\qquad (L')^*=\proj_{\spn L'}L^* .
\]
Conversely, any primitive $L''\subseteq L^*$ equals $(L/L')^*$
for $L'=L\cap(\spn L'')^\perp$. Passing to the primitive closure
can only decrease determinant, so for $L\ne0$,
\begin{equation}\label{eq:quotient-duality}
 \max_{L'\subsetneq L\ \mathrm{primitive}}\nd(L/L')=1/\tau(L^*).
\end{equation}

\begin{lemma}[Determinants under Projection]\label[lemma]{lem:det-projection}
Let $E$ be spanned by vectors of $L$ and $L'\subseteq L$ a sublattice.
Then
\[
 \det L'\geq\det(L'\cap E)\det(\proj_{E^\perp}L').
\]
In particular, $\tau(L)\geq\min\{\tau(L\cap E),\tau(\proj_{E^\perp}L)\}$.
\end{lemma}
\begin{proof}
First project $L'$ off $\spn(L'\cap E)$, using determinant multiplicativity.
Projecting further off $E$ can only decrease volume and preserves rank,
by the rationality of $E$. The last assertion follows by applying the
inequality to each nonzero sublattice $L'$.
\end{proof}

For compact convex $K$ and a full lattice $L$ in $\R^r$, set
$\mu(L,K)=\inf\set{t>0:L+tK=\R^r}$. Translating $K$ does not change
$\mu$.

\subsection{Discrete Gaussians and Lattice Covering}\label{sec:mass}
Identify $\spn L$ with $\R^r$. For $S\succ0$ put
$q_S(\vec x)=\vec x^\top S^{-1}\vec x$ and
$\rho_S(A)=\sum_{\vec x\in A}e^{-\pi q_S(\vec x)}$ for discrete $A$.
We omit $S$ when $S=I$. Poisson summation gives
\begin{equation}\label{eq:poisson}
 \rho_S(L+\vec y)\leq \rho_S(L)
     =\frac{\sqrt{\det S}}{\det L}\rho_{S^{-1}}(L^*).
\end{equation}
The inequality holds since all Fourier coefficients are nonnegative.

How does the Gaussian mass of a translate change as we widen the
Gaussian? We will use the following inequality on the dual lattice.

\begin{lemma}[{Regev and Stephens-Davidowitz~\cite[Proposition~4.2]{RSD17}}]\label[lemma]{lem:shift}
For any full-rank lattice $L$, shift $\vec y$ and $0\prec S\preceq T$,
\[
 \frac{\rho_S(L+\vec y)}{\rho_S(L)}
 \leq\frac{\rho_T(L+\vec y)}{\rho_T(L)}.
\]
\end{lemma}

Let $\Pr_S[\vec X=\vec x]\propto e^{-\pi q_S(\vec x)}$ on $L$ and write
$C_L(S)=2\pi\expect_S[\vec X\vec X^\top]$.
In \cref{sec:iteration} we need to know that widening the Gaussian
cannot decrease the variance in any direction. The link to \cref{lem:shift}
is that the variance of $\inner{\vec X,\vec v}$ determines how fast the
Gaussian mass of $L^*+t\vec v$ drops near $t=0$.

\begin{lemma}[Discrete Gaussian Covariances]\label[lemma]{lem:covariance}
For a full-rank lattice $L$ and $0\prec S\preceq T$,
\[
 C_L(S)\preceq C_L(T)\preceq T,\qquad
 C_L(S)^{1/2}\preceq C_L(T)^{1/2}.
\]
\end{lemma}
\begin{proof}
Fix $\vec v$. By Poisson summation on $L^*$ and symmetry,
\[
 f_S(t)\coloneqq\frac{\rho_{S^{-1}}(L^*+t\vec v)}{\rho_{S^{-1}}(L^*)}
 =\expect_S\cos(2\pi t\inner{\vec X,\vec v}).
\]
Differentiating twice at zero gives
\[
 f_S''(0)=-4\pi^2\expect_S\inner{\vec X,\vec v}^2
         =-2\pi\inner{\vec v,C_L(S)\vec v}.
\]
Since $T^{-1}\preceq S^{-1}$, \cref{lem:shift} gives $f_T\leq f_S$.
Both equal one at zero, so $f_S-f_T$ has a minimum there.
Thus $f_S''(0)\geq f_T''(0)$, giving $C_L(S)\preceq C_L(T)$.

For the upper bound, let $\Pr[\vec Y=\vec y]\propto
e^{-\pi\inner{\vec y,T\vec y}}$ on $L^*$. Expanding the square gives
\[
 f_T(t)=e^{-\pi t^2\inner{\vec v,T\vec v}}
          \expect e^{-2\pi t\inner{\vec Y,T\vec v}}
       \geq e^{-\pi t^2\inner{\vec v,T\vec v}},
\]
by Jensen's inequality since $\expect\vec Y=\vec 0$. Again we have equality
at zero, so $f_T''(0)\geq-2\pi\inner{\vec v,T\vec v}$ and $C_L(T)\preceq T$.

\phantomsection\label{proof:sqrt-order}Finally, if $0\preceq A\preceq B$, then $A^{1/2}\preceq B^{1/2}$
even when $A$ and $B$ do not commute
(L\"owner--Heinz~\cite[Theorem~6.4]{Serre}).
Otherwise $A^{1/2}-B^{1/2}$ has a unit eigenvector $\vec u$ with
eigenvalue $\lambda>0$. But then
\[
 \inner{\vec u,A\vec u}=\norm{B^{1/2}\vec u+\lambda\vec u}^2
 =\inner{\vec u,B\vec u}+2\lambda\inner{\vec u,B^{1/2}\vec u}+\lambda^2
 >\inner{\vec u,B\vec u},
\]
contradicting $A\preceq B$. Apply this with $A=C_L(S)$ and $B=C_L(T)$.
\end{proof}

\paragraph{A Lower Bound on the Moment Generating Function.}
We will apply the next bound even when the lattice lies in a proper
subspace. Apply $S^{-1/2}$ and project the transformed shift onto the
span of the transformed lattice. The orthogonal component contributes
the same factor to every weight, so it cancels upon normalization.

\begin{lemma}[{Regev and Stephens-Davidowitz~\cite[Corollary~3.2]{RSD17}}]\label[lemma]{lem:tilt}
For any lattice $L$, $S\succ0$ and shift $\vec y$, the covariance
of the discrete Gaussian on $L+\vec y$ with weights $e^{-\pi q_S}$
dominates that on $L$ with the same weights.
\end{lemma}
In particular, for $\vec X$ drawn on $L$ and any $\vec w$,
\begin{equation}\label{eq:mgf}
 \ln\expect e^{-2\pi\inner{\vec w,\vec X}}
 \geq 2\pi^2\expect\inner{\vec w,\vec X}^2.
\end{equation}
Indeed, replace $\vec w$ on the left by $t\vec w$. The second derivative
is $4\pi^2$ times the variance of $\inner{\vec w,\vec X}$ under the tilted
weights. Completing the square translates the Gaussian by $tS\vec w$,
so by \cref{lem:tilt} this variance is minimized at zero. Integrate twice
using symmetry at zero.

\paragraph{Covering Minkowski Averages and Sections.}
We put a density $g_i^2$ on each body $D_i$ and control the directional
derivatives of $g_i$ on average. Write $\av_i$ for the average over
$1\leq i\leq k$ and $\av_i D_i=\{k^{-1}\sum_i\vec x_i:\vec x_i\in D_i\}$.
For a compactly supported Lipschitz function $g$ on
$\R^r$, write $\cE(g)=\int_{\R^r}\nabla g(\vec x)\nabla g(\vec x)^\top\dd\vec x$.

\begin{restatable}[{\cite[Theorem~4.1]{LRR}}]{theorem}{AverageTheorem}\label[theorem]{thm:average}
Let $L$ be a full-rank lattice in $\R^n$ with $\tau(L^*)\geq1$.
For $1\leq i\leq k$, let $g_i$ be a nonnegative Lipschitz function
supported on a convex body $D_i\subset\R^n$, with $\int g_i^2=1$.
Then
\[
       \frac1k\sum_{i=1}^k\cE(g_i)\preceq I
       \quad\Longrightarrow\quad
       L+2\av_i D_i=\R^n .
\]
\end{restatable}
\ifdefined\ExtendedVersion
\altprooflink{sec:orders}
\fi
Applying \cref{thm:average} to parallel sections, Letwin, Reis, and
Rothvoss obtain a covering by the section through the mean.

\begin{corollary}[{\cite[Corollary~4.2]{LRR}, centered case}]\label[corollary]{cor:mean-section}
Let $p$ be a smooth probability density of mean zero supported on a
convex body $B\subset\R^d$. Let $L$ be a full lattice in a nonzero
subspace $F\subseteq\R^d$. If
\[
   \int_{\{p>0\}}\frac{|\partial_{\vec v}p|^2}{p}
   \leq I_0\norm{\vec v}^2\qquad(\vec v\in F),
\]
then $\mu(L,B\cap F)\leq \sqrt{I_0}/\tau(L^*)$.
\end{corollary}

For $\vec X$ with density $p$ and smooth $\psi$, integration by parts gives
$\expect\partial_{\vec v}\psi(\vec X)
=-\expect[\psi(\vec X)\partial_{\vec v}\ln p(\vec X)]$.
The bound in \cref{cor:mean-section} controls the second moment of the
logarithmic derivative. What if we can only integrate by parts along
a random direction $A\vec v$ close to $\vec v$? We use the following
smoothing lemma with $U=0$ and $V=\R^d$ in the authors' notation.

\begin{restatable}[{\cite[Lemma~4.3]{LRR}, specialized}]{lemma}{SmoothingLemma}\label[lemma]{lem:smoothing}
Let $\vec X$ take values in a convex body $C\subset\R^d$, with mean $\vec a$ in its
interior. Suppose a random linear map $A$ and a random vector $\vec R$ satisfy,
for all $\vec v\in\R^d$ and smooth $\psi$,
\[
 \expect\inner{A\vec v,\nabla\psi(\vec X)}=\expect[\psi(\vec X)\inner{\vec v,\vec R}],
 \qquad \expect\norm{(I-A)\vec v}^2\leq s^3\norm{\vec v}^2,
 \qquad \expect\inner{\vec v,\vec R}^2\leq b^2\norm{\vec v}^2,
\]
where $0<s<1$ and $b\geq0$. For every nonzero subspace $F\subseteq\R^d$ and every
full-rank lattice $L$ in $F$,
\[
 \mu(L,(C-\vec a)\cap F)\leq
 \frac{b}{(1-s)^{3/2}\tau(L^*)}.
\]
\end{restatable}
\ifdefined\ExtendedVersion
\altprooflink{sec:smoothing}
\fi

\subsection{The Wills Functional and Sign Certificates}\label{sec:criterion}

Recall $W(K)$ and $f_K$ from \cref{eq:wills}, with $W(\emptyset)=0$.
By a change of variables, $W$ is translation invariant and multiplicative
on orthogonal products. It is monotone under inclusion, so comparing a
nonempty $K$ with a diameter segment gives $W(K)\geq1+\operatorname{diam}K$.

Write $\vec p=p_K(\vec z)$ for the point of $K$ nearest to $\vec z$.
Minimizing squared distance along the segment from $\vec p$ to
$\vec x\in K$ gives
\begin{equation}\label{eq:projection}
 \inner{\vec z-\vec p,\vec x-\vec p}\leq0,\qquad
 \norm{\vec x-\vec p}^2\leq\norm{\vec z-\vec x}^2-\norm{\vec z-\vec p}^2 .
\end{equation}
Applying the first inequality at two points and adding shows that
both $p_K$ and $I-p_K$ are $1$-Lipschitz.

For $\vec Z\sim f_K$, write $\vec w=\vec Z-p_K(\vec Z)$ and
$M=M(K)=I-2\pi\expect[\vec w\vec w^\top]$ as in \cref{eq:overview-M}.
The following is the single-body case of the first variation formula
in~\cite[Section~4.4]{LRR}.

\begin{lemma}[First Variation of the Wills Functional]\label[lemma]{lem:wills-derivative}
For any nonempty compact convex $K$ and symmetric $H$,
\[
 M=\expect[Dp_K(\vec Z)],\qquad 0\preceq M\preceq I,
 \qquad \left.\frac{\dd}{\dd s}\ln W(e^{sH}K)\right|_{s=0}=\tr(HM).
\]
\end{lemma}

We also use the following form of Pr\'ekopa's theorem.

\begin{theorem}[{\cite[Theorem~6]{Prekopa}}]\label[theorem]{thm:prekopa}
If $g(\vec z,t)$ is nonnegative and log-concave on $\R^r\times I$
for an interval $I$, and $\int_{\R^r}g(\vec z,t)\dd\vec z$ is finite
for each $t\in I$, then this integral is log-concave in $t$.
\end{theorem}

The stretch in~\cite[Section~4.5]{LRR} is along a single direction.
Our search only bounds the average cost of several directions.
The same log-concavity argument lets us stretch along all of them
at once by taking $H$ to be an average of rank-one projections.

\begin{lemma}[Finite Metric Change]\label[lemma]{lem:finite-stretch}
Let $K\subseteq\R^r$ be nonempty, compact and convex. Let
$H\succeq0$ have trace one and $0<q\leq1/2$. Put
$S=(I-qH)^{-1/2}$ and $s=q/2$. Then
\[
 s\leq\ln\det S\leq s+q^2/2,\qquad
 \ln\frac{W(SK)}{W(K)}\leq s\tr(HM)+q^2/2.
\]
Moreover, every linear expansion $R$, i.e., a map with least singular
value at least one, satisfies $W(RK)\leq|\det R|W(K)$.
\end{lemma}
\begin{proof}
Apply $u\leq-\ln(1-u)\leq u+u^2$ to the eigenvalues of $qH$
to bound $\ln\det S$. To bound the weight, put $S_t=(I-tH)^{-1/2}$
for $0\leq t\leq1/2$. Changing variables gives
\[
 F(t)\coloneqq\frac{W(S_tK)}{\det S_t}
 =\int_{\R^r}\exp\left(-\pi\min_{\vec x\in K}
              \norm{S_t(\vec z-\vec x)}^2\right)\dd\vec z .
\]
The minimum is convex in $(\vec z,t)$. Indeed,
\[
 \norm{S_t\vec y}^2=\sup_{\vec u}\left(
 2\inner{\vec u,\vec y}-\vec u^\top(I-tH)\vec u\right)
\]
is jointly convex in $(\vec y,t)$, and minimizing over $\vec x\in K$
preserves convexity. Thus $F$ is log-concave by \cref{thm:prekopa}.

For any expansion $R$, changing variables and using
$\dist(R\vec z,RK)\geq\dist(\vec z,K)$ gives $W(RK)\leq|\det R|W(K)$.
Apply this to $R=S_t e^{-tH/2}$, an expansion since $-\ln(1-u)\geq u$.
We get $F(t)\leq e^{-t/2}W(e^{tH/2}K)$ with equality at zero.
Thus log-concavity and \cref{lem:wills-derivative} give
\[
 \ln\frac{W(SK)}{W(K)}
 \leq\ln\det S+\frac q2\big(\tr(HM)-1\big)\leq s\tr(HM)+q^2/2 .
\]
\end{proof}

\paragraph{Sign Certificates.}
For a $d$-dimensional subspace $E$, $d>0$, choose an isomorphism
$U:\R^d\to E$ with singular values in $[31/32,1]$. Given a rational
basis of $E$ in rational metric coordinates, we obtain a rational $U$
by orthogonalizing the basis and rescaling by powers of $32/31$.
In the ambient metric $G$, we have $U^*=U^\top G$. For a table
$b$ of points $\vec b_{\vec s}\in U^*K$, put
\[
 f_b(\vec x)=2^{-d}\sum_{\vec s\in\{-1,1\}^d}
              \vec b_{\vec s}\prod_{i=1}^d(1+s_i x_i).
\]
Let $\vec\xi$ have independent coordinates with density
$\varphi(t)=\tfrac{15}{8}(1-4t^2)^2$ on $[-1/2,1/2]$.
Put $R_b=I-Df_b(\vec\xi)$.
As in \cref{eq:overview-cert}, $b$ is a \emph{sign certificate}
with parameter $0<\eta<1$ if
\begin{equation}\label{eq:cert}
             \expect[R_b^\top R_b]\preceq(1-\eta)^2 I .
\end{equation}
By multilinearity, the means $0$ and variances $1/28$ determine
this matrix (\cref{sec:search}). Jensen's inequality gives
$\norm{I-Df_b(\vec 0)}_{\op}=\norm{\expect R_b}_{\op}\leq1-\eta$,
so $\sym Df_b(\vec 0)\succeq\eta I$, where $\sym A=(A+A^\top)/2$.

\Needspace{9\baselineskip}
\subsection{Computational Primitives}
\paragraph{Euclidean Lattice Algorithms.}
We will need both a closest vector and, when there are few lattice
points in a ball, a list of all of them. We state the results in
lattice coordinates, where a ball is an ellipsoid.

\begin{theorem}[{Micciancio and Voulgaris~\cite{MV13}, see also~\cite[Section~4.2]{DPV}}]\label[theorem]{thm:euclidean-cvp}
Given $G\in\Q^{r\times r}$ positive definite and $\vec t\in\Q^r$,
one can minimize $(\vec z-\vec t)^\top G(\vec z-\vec t)$ over
$\vec z\in\Z^r$ deterministically in time $2^{O(r)}\poly(|I|)$.
\end{theorem}

\begin{theorem}[{Dadush, Peikert, and Vempala~\cite[Proposition~4.1]{DPV}}]\label[theorem]{thm:enumerate}
Given $G\in\Q^{r\times r}$ positive definite and $\vec t\in\Q^r$, one can list
\[
 S=\set{\vec z\in\Z^r:(\vec z-\vec t)^\top G(\vec z-\vec t)\leq1}
\]
deterministically in time $2^{O(r)}(1+|S|)\poly(|I|)$.
\end{theorem}

\paragraph{Gaussian Duplication and the Midpoint Bound.}
We use the following form of the theta duplication
identity~\cite[Eq.~(1.8)]{EK} in \cref{sec:precision}.

\begin{lemma}[{\cite[Eq.~(2)]{RSD17}, see also~\cite[Lemma~3.1]{ADS}}]\label[lemma]{lem:duplication}
Let $\cH$ be a set of representatives of $\frac12 L$ modulo $L$.
For $S\succ0$ and $\vec u\in\spn L$,
\[
 \rho_S(L+\vec u)^2
 =\sum_{\vec h\in\cH}
 \rho_{S/2}(L+\vec u+\vec h)\rho_{S/2}(L+\vec h).
\]
\end{lemma}

We also use the midpoint bound of Aggarwal, Dadush,
and Stephens-Davidowitz. We state it for an arbitrary Euclidean metric.

\begin{lemma}[{\cite[Lemma~5.3 and its proof]{ADS}}]\label[lemma]{lem:midpoint}
Let $q$ be a positive definite quadratic form and
$m=\min_{\vec z\in L+\vec u}q(\vec z)$. If $\vec x,\vec y\in L+\vec u$
and $\vec x-\vec y\in2L$, then
$q(\vec x-\vec y)\leq2q(\vec x)+2q(\vec y)-4m$.
\end{lemma}

\paragraph{Restricting the Search.}
The following refinement of~\cite[Lemma~60]{RR} uses the same radius
bound for every section of the original instance. It relies on
ellipsoid rounding as stated in~\cite[Theorem~2.5.10]{DadushThesis}.

\begin{lemma}[{\cite[Lemma~5.1]{LRR}}]\label[lemma]{lem:inner-layer}
Let $\cA\subseteq\R^n$ be a rational affine space of positive dimension
and let $P\subseteq R_0 B_2^n$ be compact and convex, given by a strong
separation oracle and an integer $R_0\geq1$. Put $Q=(2^{n+5}R_0)^{n+1}$ and
$r_0=1/(16Q(n+1)^2)$. In deterministic polynomial time one can either
certify $P\cap\cA=\emptyset$, find a rational $\vec c\in\cA$ with
$\cA\cap(\vec c+r_0 B_2^n)\subseteq P$, or find $\vec a\in\Z^n$ and $k\in\Z$ with $\norm{\vec a}\leq3Q$
such that every point of $P\cap\cA\cap\Z^n$ lies on the proper
hyperplane $\inner{\vec a,\vec x}=k$ of $\cA$.
\end{lemma}

\paragraph{Optimization with a Separation Oracle.}
We need only the following special case of convex optimization
(see also Dadush~\cite[Theorem~2.5.9]{DadushThesis}). To make the bit
complexity explicit, we derive it from \cref{lem:inner-layer}.
The idea is to dilate a sublevel set until any sufficiently large
ball in it contains integer points that cannot lie in one layer.

\begin{lemma}\label[lemma]{lem:optimization}
Let $K$ be compact and convex, given by strong separation and rational
data $\vec a,r,R$ with $\vec a+rB_2^d\subseteq K\subseteq\vec a+RB_2^d$
and $0<r\leq R$. Let $f$ be convex on $K$ with a known rational
Lipschitz bound $L>0$. Suppose that at any rational point of $K$
we can compute the exact rational value of $f$ and a rational
subgradient in polynomial time. Given a rational $\epsilon>0$, we can find a rational
$\vec x\in K$ with $f(\vec x)\leq\min_K f+\epsilon$ in deterministic
polynomial time.
\end{lemma}
\begin{proof}
Let $\vec x_*$ minimize $f$ and put $m=f(\vec x_*)$. If $d=0$ or
$LR\leq\epsilon$, return $\vec a$. Put $\gamma=\epsilon/(8LR)$.
For $t\geq m+\epsilon/4$, convexity and the Lipschitz bound give
\[
 K_t\coloneqq\{\vec x\in K:f(\vec x)\leq t\}
 \supseteq (1-\gamma)\vec x_*+\gamma(\vec a+rB_2^d),
\]
since $f$ varies by at most $2LR$ on $K$.

To test a rational threshold $t$, apply \cref{lem:inner-layer} in $\R^d$ to
$M(K_t-\vec a)$ with $M=\ceil{2d/(\gamma r)}$ and outer radius $\ceil{MR}$.
To separate, undo the transformation and first query $K$. At a point
in $K$ violating $f\leq t$, a nonzero subgradient separates, and a
zero subgradient certifies emptiness.

If we obtain an inner ball with center $\vec c$, then
$\vec a+\vec c/M\in K_t$. If we obtain a layer or certify emptiness,
then $m>t-\epsilon/4$. Otherwise the scaled set would contain a ball
of radius $M\gamma r\geq2d$. Rounding its center to $\vec z\in\Z^d$
gives $d+1$ affinely independent points in the ball, namely
$\vec z,\vec z+\vec e_1,\ldots,\vec z+\vec e_d$.

Start with $m\in[f(\vec a)-LR,f(\vec a)]$ and witness $\vec a$.
At the midpoint $t$, if we find a point in $K_t$, save it and set
the upper endpoint to $t$. Otherwise set the lower endpoint to
$t-\epsilon/4$. While the interval has length greater than $\epsilon$,
each step reduces its length by at least a quarter. If $D$ clears
the denominators of $f(\vec a),LR,\epsilon/4$, then $2^kD$ clears
both endpoints after $k$ steps. Thus polynomially many calls on
inputs of polynomial bit length suffice. Once the interval has
length at most $\epsilon$, return the last saved point.
\end{proof}

We work in rational coordinates on the affine hull of $K$.
Besides linear functions, we minimize weighted squared distances
from $A\vec x+\vec b$ to a point or an axis-parallel box.
Clipping each coordinate to its interval gives the nearest point,
so the value and gradient are rational. A bound on the gradient norm
over the outer ball follows by bounding each coordinate separately.

\paragraph{Bounded Rational Formulations.}\label{sec:formulation}
If $K$ is a projection of a nonempty bounded rational polytope $P$,
we apply \cref{lem:optimization} on $P$, composing the objective with
the projection. A violated inequality separates. To find the affine
hull and the two balls, maximize the slack of each inequality by
linear programming~\cite[Theorems~10.1 and~13.4]{Schrijver}.
Rows of maximum slack zero are always tight. Averaging one feasible
point and the maximizers gives a point $\vec c$ satisfying all other
rows strictly. Thus the always tight rows define the affine hull.

If $P$ is a point, return its projection. Otherwise write
$\vec z=\vec c+F\vec y$ in a rational basis of the directions of
the affine hull. The remaining inequalities have the form
$\inner{\vec u_i,\vec y}\leq s_i$ with $s_i>0$. In these coordinates
we may take the inner radius $\min_i\{s_i/(1+\norm{\vec u_i}_1)\}$
about the origin. Summing bounds on $|y_j|$ obtained by maximizing
$\pm y_j$ gives an outer radius. All these data have polynomial bit length.

\Needspace{9\baselineskip}
\paragraph{Lattice Coordinates and Search Bounds.}
After a restriction, we need a basis for the integer points in the
new affine space.

\begin{theorem}[{Kannan and Bachem~\cite{KB79}}]\label[theorem]{thm:normal-forms}
Given an integer matrix $A$ of full row rank, we can compute in
polynomial time a unimodular $U$ with $AU=[H\ \ 0]$, where $H$ is
nonsingular and in column Hermite normal form.
\end{theorem}

For a rational affine space, clear denominators and retain independent
equations $A\vec x=\vec b$. Write $U=[U_1\ \ U_2]$ accordingly.
An integer solution exists exactly when $H^{-1}\vec b$ is integral.
Then $U_1H^{-1}\vec b$ is one, and the columns of $U_2$ form a basis
of the integer kernel.

We can also extend a basis $C$ of a primitive sublattice to a basis
of the whole lattice. In lattice coordinates, compute
$C^\top U=[H\ \ 0]$. Then $U^\top C$ has top block $H^\top$ and
all other rows zero. By primitivity its columns span all integer
points in this coordinate subspace, so $|\det H|=1$. Appending the
last columns of $U^{-\top}$ to $C$ therefore completes the basis.

To reduce integer programming to feasibility in a compact set, we
bound the search region.

\begin{lemma}[{\cite[Section~5.8, proof of Corollary~1.2]{LRR}}]\label[lemma]{lem:ip-box}
Let $A,\vec b$ be integral with entries of absolute value at most
$H\geq1$, and put $U=(2n+1)(2n)!\,H^{2n}$. If $A\vec x\leq\vec b$
has an integer solution in $n$ variables, it has one in $[-U,U]^n$.
For any rational linear objective with finite optimum over the integer
solutions, the box contains an optimal solution.
\end{lemma}

For a projected polytope we use a nonnegative combination of the
inequalities to eliminate the auxiliary variables. At an infeasible
query we scale this combination to give $0\leq-1$.

\begin{lemma}[{Farkas' Lemma~\cite[Corollary~7.1e]{Schrijver}}]\label[lemma]{lem:farkas}
For rational $D$ and $\vec h$, exactly one of
\[
 D\vec y\leq\vec h
 \qquad\text{and}\qquad
 \vec\lambda\geq\vec 0,\quad D^\top\vec\lambda=\vec 0,\quad
 \inner{\vec\lambda,\vec h}=-1
\]
is feasible. In polynomial time we can find a rational solution of
polynomial bit length by linear programming~\cite[Theorems~10.1 and~13.4]{Schrijver}.
\end{lemma}

%% file: Deterministic5 copy/3_gaussian.tex
Here $L$ denotes the rank-$r$ input lattice. In \cref{sec:ip} this
will be the dual lattice or one of its quotients. Branching on the
span of a primitive $L'\subseteq L$ projects $L^*$ to $(L')^*$.
To bound the Gaussian mass of $(L')^*$ by \cref{lem:mass}, we need
a lower bound on $\tau((L')^*)$.
Equivalently, we must bound the normalized determinant of \emph{every}
nonzero quotient of $L'$ from above.

Dadush~\cite[Theorem~2.3]{Dadush19} approximates $\tau(L)$ within
$O(\log(2r))$ in randomized time $2^{O(r)}$ by sampling discrete
Gaussians on the dual. The randomized search in~\cite[Appendix~A]{LRR}
achieves a constant factor by estimating an integral and searching
index-two sublattices. A second search~\cite[Lemma~2.2]{LRR} removes
sparse quotients. Our covariance iteration controls all quotients directly.

\Needspace{11\baselineskip}
\begin{theorem}\label[theorem]{thm:one-scale}
Let $L$ be a lattice of rank $r\geq1$ given by a rational Gram matrix
and let $b>0$ and $0<\kappa\leq1/16$ be rational. In deterministic
time $2^{O(r)}\poly(|I|,1/\kappa)$ we can either certify
\[
       \tau(L)>\frac{1-\kappa}{1+\kappa}\frac b{\sqrt e}>\frac b2
\]
or find a nonzero primitive $L'\subseteq L$ with $\nd(L'/L'')\leq b$
for every primitive sublattice $L''\subsetneq L'$, including $L''=0$.
\end{theorem}
\proofat{Section}{sec:iteration}{proof:one-scale}

Both conclusions may hold. For integer programming we take $\kappa=1/16$.
By varying $b$ and taking $\kappa$ small, we already get a factor
arbitrarily close to $\sqrt e$. Keeping the contribution of the nonzero
dual vectors in the Poisson sum gives $\sqrt e$ itself.

\begin{corollary}\label[corollary]{cor:dense}
Given $L$ as above, we can find a nonzero primitive $L'\subseteq L$
such that every nonzero quotient of $L'$ has normalized determinant
at most $\sqrt e\,\tau(L)$, in deterministic time $2^{O(r)}\poly(|I|)$.
\end{corollary}
\proofat{Section}{sec:iteration}{proof:dense}

\input{3_moments}

\subsection{The Covariance Iteration}\label{sec:iteration}

Recall that $C_L(S)$ is $2\pi$ times the second moment matrix for
weights $e^{-\pi q_S(\vec x)}$ on $L$. The next lemma explains the
square root in \cref{eq:overview-iteration}. A related stationary
point arises in the proof of~\cite[Lemma~3.4]{LRRlift}, where one
maximizes $\ln\rho_S(L)/\tr S$. Here we need progress at each step
and a guarantee at an approximate fixed point.

\begin{lemma}\label[lemma]{lem:potential-increase}
Fix a full-rank lattice $L$. For $S\succ0$ put
$f(S)=\ln\rho_S(L)-\tfrac12\tr S$ and $F(S)=C_L(S)^{1/2}$. Then
$f(F(S))\geq f(S)$.
\end{lemma}
\begin{proof}
Put $A=F(S)$, which is positive definite since $L$ spans the space.
For any $T\succ0$, Jensen's inequality and $C_L(S)=A^2$ give
\[
\begin{aligned}
 2(f(T)-f(S))
 &=2\ln\expect_S\exp\big(\pi(q_S(\vec X)-q_T(\vec X))\big)+\tr(S-T)\\
 &\geq\tr\big(A^2(S^{-1}-T^{-1})+S-T\big)\\
 &=\norm{S^{-1/2}(S-A)}_F^2-\norm{T^{-1/2}(T-A)}_F^2 .
\end{aligned}
\]
Taking $T=A$ maximizes this lower bound and makes it nonnegative.
\end{proof}

\begin{proof}[Proof of \cref{thm:one-scale}]\phantomsection\label{proof:one-scale}
Scale $L$ by $(1+\kappa)/b$. It suffices to certify
$\tau(L)>(1-\kappa)/\sqrt e$ or bound the normalized determinant of
every nonzero quotient of $L'$ by $1+\kappa$. Work in $\spn L$ and put
$R=4r+3\ceil{\log(1/\kappa)}$. Starting at $S_0=2I$, set
$S_{i+1}=F(S_i)$ until $S=S_i$ satisfies
\begin{equation}\label{eq:covariance-stop}
 F(S)\preceq S,\qquad \tr(S-F(S))\leq\epsilon\coloneqq \kappa^2/(4R).
\end{equation}
Take the primitive closure of the short vectors,
\begin{equation}\label{eq:extract}
      L'=L\cap\spn\set{\vec x\in L:q_S(\vec x)\leq R},
\end{equation}
and return $L'$ if it is nonzero. Otherwise report $\tau(L)>(1-\kappa)/\sqrt e$.

By \cref{lem:covariance}, $F$ preserves order and $F(2I)\preceq\sqrt2 I$,
so the iterates decrease. The trace starts at $2r$ and drops by more
than $\epsilon$ per step, giving $O(r/\epsilon)$ steps. In \cref{sec:round}
we achieve \cref{eq:covariance-stop} in $O(r/\epsilon)$ rational steps.
The mass comparison below holds for any updates
$F(S_i)\preceq S_{i+1}\preceq S_i$.

\paragraph{Preserving Mass on Dense Sublattices.}
Rounding can decrease $f$. For the analysis, start an exact iteration
$T_{i+1}=F(T_i)$ at any $0\prec T_0\preceq S_0$. Since
$F(T_i)\preceq F(S_i)\preceq S_{i+1}$ whenever $T_i\preceq S_i$,
we have $T_i\preceq S_i$ for all $i$. Thus \cref{lem:potential-increase} gives
\begin{equation}\label{eq:mass-comparison}
 \ln\rho_{S_i}(L)\geq\ln\rho_{T_i}(L)\geq f(T_i)\geq f(T_0).
\end{equation}

Suppose $L_0\subseteq L$ has rank $k\geq1$ and $\nd(L_0)\leq(1-\kappa)/\sqrt e$.
Take $T_0$ equal to $I$ on $\spn L_0$ and $\lambda I$ on its orthogonal
complement, $0<\lambda\leq1$. Keeping only $L_0$ and applying
\cref{eq:poisson} gives
\[
 f(T_0)\geq\ln\rho(L_0)-\tfrac12\tr T_0
 \geq -\ln\det L_0-\tfrac12(k+(r-k)\lambda).
\]
Letting $\lambda$ tend to zero gives
$\ln\rho_{S_i}(L)\geq -k\ln(1-\kappa)\geq\kappa$.

For any $L$, let $\vec X$ have the discrete Gaussian law at the stopping
width $S$. Outside $L'$ we have $z=q_S(\vec X)>R$. Split the weight
into two equal factors. Bound $ze^{-\pi z/2}\leq R e^{-\pi R/2}$ and
sum the other factor using $\rho_{2S}(L)/\rho_S(L)\leq 2^{r/2}$ from
\cref{eq:poisson} to get
\begin{equation}\label{eq:tail}
 2\pi\expect_S[q_S(\vec X)\mathbf 1_{\vec X\notin L'}]
 \leq 2\pi R\,2^{r/2}e^{-\pi R/2}< e^{-R}\leq\epsilon .
\end{equation}
Here $R\geq\max(16,4r)$ gives $2\pi R\leq e^{R/3}$ and
$R\geq4\ln(1/\kappa)$ gives $e^{-R/2}\leq\kappa^2$.
If $L'=0$, this implies
$\Pr[\vec X\ne\vec 0]\leq\epsilon/(2\pi R)<1-e^{-\kappa}$.
The preceding mass bound then gives $\tau(L)>(1-\kappa)/\sqrt e$.

\paragraph{Bounding Every Quotient.}
Suppose $L'\ne0$. Fix any primitive $L''\subsetneq L'$ and let the
rows of $P$ form an orthonormal basis of $\spn L'\cap(\spn L'')^\perp$.
Write $PL'$ for the resulting rank-$d$ quotient and put $Q=PSP^\top$.
Following the lattice lift of~\cite[Section~3.1]{LRRlift}, consider
\begin{equation}\label{eq:lift}
 g(\vec x)=\frac{e^{-\pi q_Q(\vec x)}}{\rho_Q(PL'+\vec x)},
 \qquad \int_{\R^d}g(\vec x)\dd\vec x=\det(PL').
\end{equation}
Indeed, the translates of $g$ by $PL'$ sum to one. We will bound $g$
by a Gaussian using the stopping condition. The only difficulty is that
$Q$ may have arbitrarily small eigenvalues.

Put $\vec w=P^\top Q^{-1}\vec x$ and let $\vec X'$ have the law of
$\vec X$ conditioned on $L'$. For $\vec y\in PL'$, the minimum-$q_S$
lift of $\vec y$ in $\R^r$ is $\vec z=SP^\top Q^{-1}\vec y$.
Subtracting $\vec z$ from the lattice lifts in $L'$ gives a translate
of $L''$ in $\ker P$, orthogonal to $\vec z$ in the $q_S$ metric.
Its mass is at most $\rho_S(L'')$ by \cref{eq:poisson}, after projecting
the shift onto $\spn L''$ in this metric. Thus
\[
 \Pr[P\vec X'=\vec y]\leq e^{-\pi q_Q(\vec y)}
       \frac{\rho_S(L'')}{\rho_S(L')}\leq e^{-\pi q_Q(\vec y)}.
\]
Expanding the denominator of $g$ and using \cref{eq:mgf} gives
\[
 \frac1{g(\vec x)}
 =\sum_{\vec y\in PL'} e^{-\pi q_Q(\vec y)-2\pi\inner{Q^{-1}\vec x,\vec y}}
 \geq\expect e^{-2\pi\inner{\vec w,\vec X'}}
 \geq\exp\big(2\pi^2\expect\inner{\vec w,\vec X'}^2\big).
\]

Since $\vec w^\top S\vec w=q_Q(\vec x)$, Cauchy--Schwarz and
\cref{eq:tail} give
\[
 2\pi\expect\inner{\vec w,\vec X'}^2
 \geq\norm{F(S)\vec w}^2-\epsilon q_Q(\vec x).
\]
Write $D=S-F(S)$. By \cref{eq:covariance-stop}, $0\preceq D\preceq S$
and $D^2\preceq\epsilon D$. Thus $\norm{D\vec w}^2\leq\epsilon q_Q(\vec x)$.
Using $PS\vec w=\vec x$ and completing the square gives
\[
 \norm{F(S)\vec w}^2
 \geq(1-\kappa)\norm{S\vec w}^2-(1/\kappa-1)\norm{D\vec w}^2
 \geq(1-\kappa)\norm{\vec x}^2-(1/\kappa-1)\epsilon q_Q(\vec x).
\]
Hence, with $\theta=\epsilon/\kappa=\kappa/(4R)$,
\begin{equation}\label{eq:lift-error}
 g(\vec x)\leq e^{-\pi(1-\kappa)\norm{\vec x}^2+\pi\theta q_Q(\vec x)}.
\end{equation}

\paragraph{Canceling the Error.}
The error in \cref{eq:lift-error} can be large precisely where the
numerator of $g$ is small. To exploit this, choose $d$ independent
projections of the short vectors in \cref{eq:extract}. Each has
$q_Q$ at most $R$, since projection minimizes the squared length
over real lifts. Express $\vec x$ in this basis and independently
round each coefficient to an adjacent integer, preserving its mean.
Each rounding error has variance at most $1/4$, so the expected
$q_Q$ of the error vector is at most $dR/4$. Keeping just one such
term in the denominator of $g$ gives
$g(\vec x)\leq e^{\pi dR/4-\pi q_Q(\vec x)}$.
Raise this bound to the power $\theta$ and \cref{eq:lift-error} to
$1-\theta$. Multiplying leaves a term $-\pi\theta^2q_Q(\vec x)\leq0$ in the exponent. Integrating in
\cref{eq:lift} gives
\begin{equation}\label{eq:constant}
 \nd(PL')\leq\frac{e^{\pi\kappa/16}}{\sqrt{(1-\theta)(1-\kappa)}}
 \leq1+\kappa .
\end{equation}
For the last inequality use $\theta\leq\kappa/64$ and
$-\ln(1-t)\leq16t/15$ for $0\leq t\leq1/16$, while
$\ln(1+\kappa)\geq16\kappa/17$. Scaling back proves the claim.

\paragraph{Running Time.}
Use \cref{lem:moments} in each of the $O(r/\epsilon)$ steps and
\cref{thm:euclidean-cvp} to find shortest representatives modulo $2L$.
\Cref{sec:round} shows how these give \cref{eq:extract} and implements
the iteration in deterministic time $2^{O(r)}\poly(|I|,1/\kappa)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:dense}]\phantomsection\label{proof:dense}
To remove the small loss in the approximation factor we need some
slack in the Poisson bound. How much log mass did we discard on the dual?
Take $\kappa=4^{-r-9}$. On the scaled lattice, suppose a rank-$k$
sublattice $L_0$ has $\nd(L_0)\leq(1+4\kappa)/\sqrt e$. We claim the
log mass stays at least $\kappa$, so the iteration returns a sublattice.

The preceding proof covers $\nd(L_0)\leq(1-\kappa)/\sqrt e$.
Otherwise put $a=15/4$ and give $\vec Y$ weights
$e^{-\pi\norm{\vec y}^2/a}$ on $L_0^*$. At this width the nonzero
vectors have appreciable mass, since by \cref{eq:poisson},
\[
 Z=\rho_{aI}(L_0^*)\geq(\sqrt a\,\nd(L_0))^k
   \geq\big((1-\kappa)\sqrt{a/e}\big)^k\geq(7/6)^k\geq1+k/6.
\]
Hence $\Pr[\vec Y\ne\vec 0]\geq k/(k+6)$. By \cref{lem:covariance},
$2\pi\expect\norm{\vec Y}^2\leq ak$. Returning to width one and
applying Jensen's inequality gives
\[
 \rho(L_0^*)-1=(Z-1)\expect\big[e^{-\pi(1-1/a)\norm{\vec Y}^2}
                      \mid\vec Y\ne\vec 0\big]
 \geq (k/6)e^{-11(k+6)/8}>(k/6)4^{-k-6}.
\]
Since $\ln(1+x)\geq x/2$ for $0\leq x\leq1$, this yields
$\ln\rho(L_0^*)\geq(k/12)4^{-k-6}\geq5k\kappa$ by our choice of $\kappa$.
Keeping this term in the bound on $f(T_0)$ gives
$\ln\rho_{S_i}(L)\geq-k\ln(1+4\kappa)+5k\kappa\geq\kappa$.
Scaling back, we obtain the stronger certificate
\begin{equation}\label{eq:dense-cert}
         \tau(L)>\frac{1+4\kappa}{1+\kappa}\frac b{\sqrt e}.
\end{equation}

Let $U\geq2$ be an integer bounding the absolute row sums of the Gram
matrix and its inverse, of polynomial bit length. The singular values
of the basis lie in $[1/\sqrt U,\sqrt U]$, so $\tau(L)$ does too
since every nonzero sublattice of $\Z^r$ has determinant at least one.
At $b=1/U$ we must obtain a certificate and at $b=2U$ a sublattice.
Bisect this interval, keeping a certificate at the lower endpoint and
a sublattice at the upper endpoint, until their ratio is at most
$1+\kappa$. By \cref{eq:dense-cert}, the upper endpoint is then below
$\sqrt e\,(1+\kappa)^2\tau(L)/(1+4\kappa)<\sqrt e\,\tau(L)$.
There are $O(\log U+r)$ calls. The polynomial dependence on $1/\kappa$
in \cref{thm:one-scale} costs $2^{O(r)}$ time.
\end{proof}

\paragraph{Bounding the Gaussian Mass.}
If the lattice has no dense sublattice, the iteration must return
zero. The mass comparison then bounds the \emph{initial} mass from
above. This gives the bound we need for branching
(\cref{sec:cost}). It also follows by combining the averaging argument
of Dadush and Regev~\cite[Lemma~5.3]{DR16} with the lattice lift
of~\cite[Theorem~1.1]{LRRlift}.

\begin{lemma}\label[lemma]{lem:mass}
For every lattice $L$ of rank $r\geq1$,
$\rho(L)\leq(1+e/\tau(L)^2)^{r/2}$.
\end{lemma}
\begin{proof}
First suppose $\tau(L)\geq1$. We use only the analysis of the exact
iteration, which applies to arbitrary real lattices. For $0<\kappa\leq1/16$,
start at $2I$ on $\widehat L=(1+2\kappa)L$ with no further rescaling.
Any nonzero sublattice returned would have normalized
determinant at most $1+\kappa$ by \cref{eq:constant}, contradicting
$\tau(\widehat L)\geq1+2\kappa$. Thus at the stopping width $S$,
\cref{eq:tail} gives $\ln\rho_S(\widehat L)<\kappa$.
Comparing with $T_0=tI$ in \cref{eq:mass-comparison} gives
\[
 \ln\rho_{tI}(\widehat L)-rt/2\leq\ln\rho_S(\widehat L)<\kappa
 \qquad(0<t\leq1).
\]
Letting $\kappa$ decrease to zero gives $\rho_{tI}(L)\leq e^{rt/2}$
by monotone convergence.

For general $L$, put $a=\tau(L)$ and apply this bound to $L/a$.
If $a\geq1$, take $t=1/a^2$ to get
$\rho(L)^{2/r}=\rho_{tI}(L/a)^{2/r}\leq e^t\leq1+(e-1)t$.
If $a<1$, \cref{eq:poisson} gives
$\rho(L)\leq a^{-r}\rho(L/a)\leq a^{-r}e^{r/2}$
since $\rho(L^*)\leq\rho(aL^*)$.
\end{proof}

\subsection{Rounding the Covariance Iteration}\label{sec:round}

In this subsection polynomial bounds are in $|I|$ and $1/\kappa$.
We round up to preserve mass on dense sublattices. To keep
$S_{i+1}\preceq S_i$, we round up by \emph{slightly less} at each step.
Put
\[
 N=\ceil{4r/\epsilon},\qquad \xi=\frac{\epsilon}{2r(N+1)}.
\]
At step $0\leq i<N$, compute a rational self-adjoint $W_i$ satisfying
$F(S_i)\preceq W_i\preceq F(S_i)+\xi I$ and put
$S_{i+1}=W_i+(N-i)\xi I$. Thus
\[
 F(S_i)+(N-i)\xi I\preceq S_{i+1}
              \preceq F(S_i)+(N-i+1)\xi I .
\]
In particular, $S_1\preceq(\sqrt2+\epsilon/(2r))I\preceq S_0$.
If $S_i\preceq S_{i-1}$, monotonicity gives
$S_{i+1}\preceq F(S_{i-1})+(N-i+1)\xi I\preceq S_i$.

Stop at the first $i$ with $\tr(S_i-S_{i+1})\leq\epsilon/2$.
Such an $i$ exists because $N\epsilon/2\geq2r=\tr S_0$.
Since $0\preceq S_{i+1}-F(S_i)\preceq\epsilon I/(2r)$,
$S=S_i$ satisfies \cref{eq:covariance-stop}.

\paragraph{Computing the Update.}
Work in coordinates of the scaled lattice with Gram matrix $G$.
For a Gaussian point with coefficients $\vec z$, the exponent is
$-\pi\vec z^\top GS_i^{-1}\vec z$ and $C_L(S_i)$ is represented by
$MG$ with $M=2\pi\expect[\vec z\vec z^\top]$.
Use \cref{lem:moments} with $\vec c=\vec 0$, precision matrix $GS_i^{-1}$ and entrywise
error at most $a/(2r\max(1,\tr G))$, where $a=\xi^2/8$.
Round symmetrically on a fixed dyadic grid with the same error allowance
to obtain $\widehat M$. Since $\norm G_{\op}\leq\tr G$, we have
$\norm{G^{1/2}(\widehat M-M)G^{1/2}}_{\op}\leq a$.
Put $A=\widehat M G+aI$. In the stored metric,
$C_L(S_i)\preceq A\preceq C_L(S_i)+2aI\preceq3I$.
Since $2a=\xi^2/4$, we have $F(S_i)^2\preceq A\preceq(F(S_i)+(\xi/2)I)^2$.
By \hyperref[proof:sqrt-order]{monotonicity of the square root},
$F(S_i)\preceq A^{1/2}\preceq F(S_i)+(\xi/2)I$.

To approximate the square root from above, let $m=\ceil{4/\xi}$ and
separate the even and odd powers in
\[
                 (2+z)^m=p(z^2)+zq(z^2).
\]
Substituting $z=-\sqrt x$ gives, for $0\leq x\leq3$,
\[
 0\leq\frac{p(x)}{q(x)}-\sqrt x
 =\frac{(2-\sqrt x)^m}{q(x)}
 \leq\frac{2^m}{q(0)}=\frac2m\leq\frac{\xi}{2},
\]
since $q$ has nonnegative coefficients and $q(0)=m2^{m-1}$.
Applying this in a $G$-orthonormal eigenbasis of $A$ shows that
$W_i=p(A)q(A)^{-1}$ works. The estimate is uniform down to zero,
so we need no lower bound on the least eigenvalue of $A$.

Both polynomials have degree at most $m$ and integer coefficients
bounded by $3^m$. Since $m$ is polynomial in $r$ and $1/\kappa$, we can evaluate
them exactly and invert $q(A)$ in polynomial time. Indeed, a common
denominator of $A$ raised to the power $m$ clears both evaluations.
The fixed grid and $M\preceq2G^{-1}$ bound the bit length of $A$
independently of the previous iterate. Rational inversion gives the
same polynomial bound for the next precision matrix $GS_{i+1}^{-1}$.

\paragraph{Extracting the Sublattice.}
For each coset $\vec u+2L$, find a shortest representative in the
metric $q_S$. In lattice coordinates this is \cref{thm:euclidean-cvp}
with Gram matrix $4GS^{-1}$ and target $-\vec u/2$.
Consider a vector $\vec x\in L$ with
$q_S(\vec x)\leq R$, and let $\vec y$ represent its class. If
$\vec x\ne\pm\vec y$, write $\vec x$ as the sum of
$(\vec x+\vec y)/2$ and $(\vec x-\vec y)/2$. Both lie in $L$ and
both are strictly shorter than $\vec x$ in this metric, by the
parallelogram identity and $q_S(\vec y)\leq q_S(\vec x)$. Induction
on length shows that the representatives of squared length at most
$R$ span all such $\vec x$. Their lattice coordinates have squared
norm at most $R\tr((GS^{-1})^{-1})$, hence polynomial bit length.
Keep a maximal independent subset and use \cref{thm:normal-forms}
to intersect its span with $\Z^r$ in these coordinates. This gives
exactly the primitive sublattice in \cref{eq:extract}.

%% file: Deterministic5 copy/3_moments.tex
\subsection{Computing Discrete Gaussian Moments}\label{sec:precision}

Each step of our iteration needs the covariance of a discrete Gaussian.
Even in one dimension, exponentially many points can have appreciable
weight. We start with a narrow Gaussian, for which closest vector
queries suffice, and repeatedly double the variance parameter while
keeping track of just $2^r$ cosets. Even for an arbitrary rational
shift we need only three such tables.

\begin{lemma}\label[lemma]{lem:moments}
Let $Q\in\Q^{r\times r}$ be positive definite and $\vec c\in\Q^r$.
Give $\vec Z$ weights $e^{-\pi\vec z^\top Q\vec z}$ on $\vec c+\Z^r$.
For any integer $p\geq0$, we can compute $2\pi\expect[\vec Z\vec Z^\top]$
and the natural logarithms of the Gaussian masses of $\vec c+\Z^r$
and all its $2^r$ cosets modulo $2\Z^r$ to entrywise error $2^{-p}$ in deterministic time
$2^{O(r)}\poly(|I|+p)$.
\end{lemma}
\begin{proof}
Let $\cH=\{0,1/2\}^r$ with addition modulo $\Z^r$. Put
$q(\vec x)=\vec x^\top Q\vec x$ and choose an integer $U\geq2$ of
polynomial bit length bounding the absolute row sums of $Q$ and $Q^{-1}$.
Thus $\norm{\vec x}^2/U\leq q(\vec x)\leq U\norm{\vec x}^2$.
Let $Z_t(\vec u)$ and $R_t(\vec u)$ denote the mass and normalized
second moment matrix on $\vec u+\Z^r$ with weights $e^{-\pi t q(\vec x)}$,
for $t>0$. To compute $2\pi R_1(\vec c)$ and the log masses, start
at large $t$ and repeatedly halve it.

Let $\vec X,\vec Y$ be independent samples at $(t,\vec u)$ and put
$\vec A=(\vec X+\vec Y)/2$ and $\vec D=(\vec X-\vec Y)/2$.
For each $\vec h\in\cH$, the pairs with $\vec D\equiv\vec h\bmod\Z^r$
map bijectively to
$(\vec u+\vec h+\Z^r)\times(\vec h+\Z^r)$, with inverse
$(\vec A+\vec D,\vec A-\vec D)$. Since
$q(\vec X)+q(\vec Y)=2q(\vec A)+2q(\vec D)$, conditional on $\vec h$
the two points $\vec A,\vec D$ are independent discrete Gaussians
at $2t$. The total weight of each class is the corresponding term
in \cref{lem:duplication},
\[
 Z_t(\vec u)^2=\sum_{\vec h\in\cH}w_{\vec h},\qquad
 w_{\vec h}=Z_{2t}(\vec u+\vec h)Z_{2t}(\vec h).
\]
Taking expectations in
\[
 \tfrac12(\vec X\vec X^\top+\vec Y\vec Y^\top)
 =\vec A\vec A^\top+\vec D\vec D^\top
\]
and conditioning on $\vec h$ gives
\[
 R_t(\vec u)=\frac{\sum_{\vec h} w_{\vec h}
        (R_{2t}(\vec u+\vec h)+R_{2t}(\vec h))}{\sum_{\vec h} w_{\vec h}} .
\]
Thus we only need shifts in
$\cH\cup(\vec c+\cH)\cup(\vec c/2+\cH)$ modulo $\Z^r$.
Adding $\vec h\in\cH$ preserves each of these three sets. The last
one gives the parity classes at $t=4$.

\paragraph{Initializing the Table.}
Fix a working precision $P$ and any of these shifts $\vec u$.
In each $\vec u+\vec e+2\Z^r$,
$\vec e\in\{0,1\}^r$, retain one minimizer $\vec y_{\vec e}$ of $q$
using \cref{thm:euclidean-cvp} with $G=4Q$ and target
$-(\vec u+\vec e)/2$.
Each parity class meets $[-1,1]^r$, so $q(\vec y_{\vec e})\leq rU$.
Put $m=\min_{\vec e}q(\vec y_{\vec e})$. By \cref{lem:midpoint} and
minimality of $\vec y_{\vec e}$, every omitted
$\vec y=\vec y_{\vec e}+\vec v$ in this coset satisfies
\[
 q(\vec y)-m\geq q(\vec v)/4\geq\norm{\vec v}^2/(4U).
\]
Divide all weights by $e^{-\pi tm}$ so the retained denominator is
at least one. Restoring this factor in the log mass gives
\[
 \ln Z_t(\vec u)\approx-\pi tm+
       \ln\sum_{\vec e}\exp\big(-\pi t(q(\vec y_{\vec e})-m)\big).
\]
With $W=1+rU^2$, the truncation error in each log mass and each moment
entry is at most
\[
       2^r\sum_{\ell\geq 1}3^{r\ell}4(W+\ell)e^{-\pi t\ell/(4U)} .
\]
At most $(1+2\sqrt\ell)^r\leq3^{r\ell}$ vectors $\vec v$ have squared
length $\ell$. The retained squared norms are at most $rU^2$, so
each omission costs at most its rescaled weight times
$\norm{\vec y}^2+rU^2\leq4(W+\ell)$ in the average, and at most its
weight in the log mass by $\ln(1+x)\leq x$. Using
$W+\ell\leq W2^\ell$ and summing the geometric series gives error
at most $2^{-P}$ for $t\geq 100U(P+r+\ceil{\log U}+1)$.

\paragraph{Controlling the Error.}
Start at the least power $2^j$ above this threshold and halve $t$ to
$1$. Initially the exact moment entries have magnitude at most $W$
by the truncation bound. Each step at most doubles this bound, so
$K=2^{j+1}W$ suffices throughout. Store log masses to control
relative error even for tiny masses. Allow arithmetic error
$\delta=2^{-P}$ per entry per step. Let $D$ bound the absolute errors
in log masses and in moment entries divided by $K$.

One step replaces $D$ by at most $10D+\delta$. Log weights change by
at most $2D$, hence log masses by at most $D$ after the square root.
Interpolate log weights linearly with slopes $|a_i|\leq2D$.
The normalized weights satisfy
$\theta_i'=\theta_i(a_i-\sum_k \theta_k a_k)$, so $\sum_i|\theta_i'|\leq4D$.
Thus averaging sums of two entries costs at most $2KD+2K\cdot4D$
in moment error before rounding. Starting at $D=2\delta$ gives
$D\leq3\cdot10^j\delta$ throughout the $j$ steps. Choose $P\geq p+10$ so that
$3K\cdot10^j\delta\leq2^{-p-5}$.
We can do this before computing any tables, since $j$ and $K$ depend
only on $P,r,U$. Doubling $P$ until the bound holds uses polynomial
precision since $j=O(\ln U+\ln(P+r+\ln U))$.

The table at $t=4$ already gives $\ln Z_4((\vec c+\vec e)/2)$ to error $2^{-p}$
for every $\vec e\in\{0,1\}^r$. These are the desired log masses since
$Z_4((\vec c+\vec e)/2)=\sum_{\vec z\in\vec c+\vec e+2\Z^r}e^{-\pi q(\vec z)}$
for each parity class.
At $t=1$, read off $\ln Z_1(\vec c)$ and multiply the approximate
$R_1(\vec c)$ by $2\pi$ to additional error at most $2^{-p-3}$ and
round to the nearest multiple of $2^{-p}$. The total error is at most
$(2\pi/32+1/8+1/2)2^{-p}<2^{-p}$.

At each halving step put $M=\max_{\vec h}\ln w_{\vec h}$ and compute
\[
 \ln Z_t(\vec u)=\tfrac12\left(M+\ln\sum_{\vec h}
                         \exp(\ln w_{\vec h}-M)\right).
\]
Use the same rescaled weights for moments. At initialization use
log weights $-\pi t(q(\vec y_{\vec e})-m)$, whose maximum is zero.
In both cases the rescaled denominator lies in $[1,2^r]$. Discard a
term if its log weight relative to the maximum, computed to within
one, is below $-4(P+r+\ceil{\log K}+10)$. Even allowing for this
unit of error, all discarded terms together cost less than $\delta/8$.
By the denominator bound, $O(P+r+\ln K)$ fractional bits with a
sufficiently large constant suffice for the remaining terms and sums.
The maximum absolute log mass starts at most $\pi 2^jrU+O(r)$ and
increases by at most $O(r)$ per step, so the integer parts need
polynomially many bits. Range reduction and Taylor
series suffice for the elementary functions. Each table has at most $3\cdot2^r$
entries of $2^r$ terms each. Including the initial closest vector
queries, the total time is $2^{O(r)}\poly(|I|+p)$.
\end{proof}

%% file: Deterministic5 copy/5_integration.tex
\subsection{A Sign Table from Gaussian Motion}\label{sec:step}

By \cref{lem:wills-derivative}, $M=M(K)=\expect[Dp_K(\vec Z)]$ for
$\vec Z\sim f_K$. How can we find cheap directions to stretch in a
given subspace $E$ without computing $M$?

\begin{theorem}\label[theorem]{thm:step}
Given a nonempty compact convex set $K\subset\R^r$, a nonzero subspace
$E$ of dimension $d$ in rational metric coordinates, and an integer $j\geq1$,
we can deterministically find either a certificate for $K$ on $E$ with
$\eta_j=1/(256j^4)$ or a self-adjoint $H$ satisfying
\[
 H\succeq0,\quad \tr H=1,\quad \operatorname{im}H\subseteq E,\qquad
                     \tr(HM)\leq3/(8j^2).
\]
The time is $2^{O(r)}\poly(|I|,j,W(K))$, given a bounded rational
formulation for $K$, possibly with auxiliary variables, or a strong
separation oracle with known relative inner and outer balls in the
stored coordinates. Here $|I|$ includes the encodings of the metric,
affine space and ball bounds in the oracle case.
\end{theorem}
\prooflink{Section}{sec:search}

Fix $K$ and $E$ as above. We use coordinate widths to bound the
search for a table satisfying
\cref{eq:cert}. Since $\operatorname{diam}K\leq W(K)-1$, the same
weight pays for searching and branching. We never compute $W(K)$.

\paragraph{Moving a Point While Preserving Its Distribution.}
For the analysis alone, we construct a table whose derivative at zero
approximates a multiple of $M$ on $E$. For uniform signs $\vec\sigma$
and $\vec b_{\vec s}=\expect[\vec Y\mid\vec\sigma=\vec s]$, column $i$
of $Df_b(\vec 0)$ is half the difference between the means of $\vec Y$
given $\sigma_i=1$ and $\sigma_i=-1$. To measure the response of $p_K$
to motion, we use the signs of the initial velocity. Straight-line
motion would change the law under which we want to average $Dp_K$.
The following motion preserves it.

\begin{lemma}[Stationary Gaussian Motion]\label[lemma]{lem:flow}
Let $\vec Z_0\sim f_K$ and $\vec V_0\sim\cN(\vec 0,I_r)$ be independent. Write
$\vec w(\vec z)=\vec z-p_K(\vec z)$ and consider the flow
\[
 \dot{\vec Z}_t=\vec V_t,\qquad \dot{\vec V}_t=-2\pi\vec w(\vec Z_t).
\]
For every $t$, $(\vec Z_t,\vec V_t)$ has the same law as
$(\vec Z_0,\vec V_0)$. Moreover, for $0<h\leq1/8$,
$\norm{D_{\vec V_0}\vec Z_h-hI}_{\op}\leq2h^3$ almost surely.
\end{lemma}
\begin{proof}
Let $\Phi_t$ be the flow of the globally Lipschitz field
$\vec a(\vec z,\vec v)=(\vec v,-2\pi\vec w(\vec z))$. The field has
zero divergence and is orthogonal to the gradient of the initial density
$p\propto e^{-\pi\dist(\vec z,K)^2-\norm{\vec v}^2/2}$ since
$\nabla_{\vec z}\dist(\vec z,K)^2=2\vec w(\vec z)$.
Thus $\operatorname{div}(p\vec a)=0$. For smooth compactly supported
$f$, put $g=f\circ\Phi_t$. By the flow property and integration by parts,
\[
 \frac{\dd}{\dd t}\int (f\circ\Phi_t)p
 =\left.\frac{\dd}{\dd s}\int (g\circ\Phi_s)p\right|_{s=0}
 =\int\inner{\nabla g,\vec a}p=0 .
\]
Here $g$ is Lipschitz, hence differentiable almost everywhere, and
continuity of the inverse flow keeps the supports in a common compact
set over bounded times. This proves stationarity.

Change the initial velocity by $\vec u\ne\vec 0$ and denote differences
by $\Delta$. Integrating twice gives
\[
 \Delta\vec Z_t=t\vec u-2\pi\int_0^t(t-s)\Delta\vec w(\vec Z_s)\dd s .
\]
Put $B=\sup_{0<t\leq h}\norm{\Delta\vec Z_t}/(t\norm{\vec u})$,
finite since the ratio tends to one at zero.
Since $I-p_K$ is $1$-Lipschitz by \cref{eq:projection},
$\norm{\Delta\vec w}\leq\norm{\Delta\vec Z}$. Using
$\int_0^t(t-s)s\dd s=t^3/6$, we get $B\leq1+\pi h^2B/3$. Hence
\[
 \norm{\Delta\vec Z_h-h\vec u}
 \leq\frac{\pi h^3}{3-\pi h^2}\norm{\vec u}\leq2h^3\norm{\vec u}.
\]
Lipschitz dependence on the initial conditions gives the derivative
bound almost surely.
\end{proof}

\paragraph{Conditioning on the Signs of the Velocity.}
Recall $U:\R^d\to E$ with singular values in $[31/32,1]$ from
\cref{sec:criterion}. For our table in $C=U^*K$, we need an
integration-by-parts formula for Gaussian signs.

\begin{lemma}[Gaussian Signs]\label[lemma]{lem:gaussian-sign}
Let $G\sim\cN(0,1)$, with density $\phi$, and define
\[
 k(t)=\frac{\int_{|t|}^\infty\phi(u)\dd u}{\phi(t)}
       =\int_0^\infty e^{-|t|s-s^2/2}\dd s.
\]
Then $k$ is $1$-Lipschitz, $0\leq k\leq\sqrt{\pi/2}$, and for any
Lipschitz function $F$,
\[
 \expect[\operatorname{sign}(G)F(G)]=\expect[k(G)F'(G)],
 \qquad \expect k(G)=\sqrt{2/\pi}.
\]
\end{lemma}
\begin{proof}
The integral representation gives $k\leq\sqrt{\pi/2}$. The Lipschitz
constant is at most $\int_0^\infty se^{-s^2/2}\dd s=1$.
Since $(k\phi)'(t)=-\operatorname{sign}(t)\phi(t)$ almost everywhere,
integration by parts gives the identity. Set $F(t)=t$ for the last equality.
\end{proof}

\begin{lemma}\label[lemma]{lem:witness}
For every $0<h\leq1/8$ there is a table
$b^\circ$ with entries in $C=U^*K$ such that $f=f_{b^\circ}$ satisfies
\[
 \sup_{\norm{\vec x}_\infty\leq1/2}\norm{Df(\vec x)}_{\op}\leq6h/5,
 \qquad
 \norm{Df(\vec 0)-\sqrt{2/\pi}\,h\,U^*MU}_{\op}\leq3h^2 .
\]
\end{lemma}
\begin{proof}
We may assume $U$ is an isometry. Replace $K$ by
$\widetilde K=K\times\{\vec 0\}$ and $U$ by the isometry
\[
 \widetilde U\vec x=(U\vec x,(I-U^*U)^{1/2}\vec x).
\]
Since $p_{\widetilde K}(\vec z,\vec y)=(p_K(\vec z),\vec 0)$, we have
$M(\widetilde K)=M(K)\oplus0$. Thus $U^*K$ and $U^*MU$ are unchanged.

Run the motion of \cref{lem:flow} and put
\[
 \vec G_t=U^*\vec V_t,\qquad \vec Y=U^*p_K(\vec Z_h),\qquad
 \vec\sigma=\operatorname{sign}(\vec G_0).
\]
At each $t$, $\vec G_t$ is standard Gaussian and independent of
$\vec Z_t$. By stationarity $p_K$ is differentiable at $\vec Z_h$
almost surely. Put $\vec b_{\vec s}^\circ=\expect[\vec Y\mid\vec\sigma=\vec s]\in C$.
Uniformity of the signs gives
\[
 f(\vec x)=\expect\left[\vec Y\prod_i(1+x_i\sigma_i)\right].
\]
The orthogonal decomposition
$\vec V_0=U\vec G_0+(I-UU^*)\vec V_0$ has independent Gaussian
components. Holding the second component and $\vec Z_0$ fixed gives
\[
            D_{\vec G_0}\vec Y=U^*Dp_K(\vec Z_h)(D_{\vec V_0}\vec Z_h)U .
\]

For $\norm{\vec x}_\infty\leq1/2$, write $\expect_{\vec x}$ for expectation tilted by
$\prod_i(1+x_i\sigma_i)$, which has mean one. Differentiating in $x_i$
replaces $1+x_i\sigma_i$ by $\sigma_i$. The other factors are constant
in $(\vec G_0)_i$, so we may apply \cref{lem:gaussian-sign} in this
coordinate. Restoring the missing factor in the tilted expectation gives
\[
 Df(\vec x)=\expect_{\vec x}\left[D_{\vec G_0}\vec Y\,
         \diag_i\left(\frac{k((\vec G_0)_i)}{1+x_i\sigma_i}\right)\right].
\]
To bound this derivative, average over the signs before bounding the
diagonal entries. Since $k$ is even, for $G\sim\cN(0,1)$ we have
\[
 \expect_{\vec x}\frac{k((\vec G_0)_i)^2}{(1+x_i\sigma_i)^2}
 =\frac{\expect k(G)^2}{1-x_i^2}
 \leq\frac{\sqrt{\pi/2}\,\expect k(G)}{1-x_i^2}\leq\frac43 .
\]
The first factor $D_{\vec G_0}\vec Y$ has norm at most $h+2h^3$ by
\cref{lem:flow}. Applying Jensen's inequality to the product acting on
any unit vector gives $\norm{Df(\vec x)}_{\op}\leq(h+2h^3)\sqrt{4/3}<6h/5$.

At zero, replace $D_{\vec V_0}\vec Z_h$ by $hI$ at cost at most
$2h^3\sqrt{\pi/2}$ in operator norm. To use independence at time $h$,
we next replace $\vec G_0$ inside $k$ by $\vec G_h$.
For each $i$, the equation for the velocity, Cauchy--Schwarz and
$2\pi\expect[\vec w\vec w^*]\preceq I$ give
\[
 \expect|(\vec G_h-\vec G_0)_i|^2
 \leq 4\pi^2 h\int_0^h
     \expect\inner{U\vec e_i,\vec w(\vec Z_t)}^2\dd t
 \leq 2\pi h^2 .
\]
Put $D_t=\diag_i(k((\vec G_t)_i))$ and $A=U^*Dp_K(\vec Z_h)U$.
For any unit vector $\vec v$, Jensen's inequality, $\norm A_{\op}\leq1$
and the Lipschitz bound for $k$ give
\[
 \norm{\expect[A(D_h-D_0)]\vec v}^2
 \leq\expect\norm{(D_h-D_0)\vec v}^2
 \leq\sum_i v_i^2\expect|(\vec G_h-\vec G_0)_i|^2\leq2\pi h^2 .
\]
Thus the second error is at most $\sqrt{2\pi}\,h^2$ in any dimension.
Independence now gives
\[
 h\expect[A]\,\expect[D_h]
 =\sqrt{2/\pi}\,h\,U^*MU .
\]
The two errors sum to less than $3h^2$.
\end{proof}

\subsection{Turning Failed Tests into a Cheap Stretch}\label{sec:search}
If a test fails in a direction expensive to stretch, the correction
moves us closer to the table $b^\circ$ of \cref{lem:witness}.
We bound the average cost by summing this progress.

\begin{proof}[Proof of \cref{thm:step}]
Choose rational $U$ as in \cref{sec:criterion}. Put $h=1/(32j^2)$,
$\eta=4h^2$, $\delta=1-\eta$ and $C=U^*K$. On tables use the inner product
$\inner{b,u}=2^{-d}\sum_{\vec s}\inner{\vec b_{\vec s},\vec u_{\vec s}}$.
Thus the set of tables $\mathcal C=C^{\{-1,1\}^d}$ has the same diameter
as $C$. For each $i$, maximize $\pm\inner{U\vec e_i,\vec x}$
over $K$ to additive error one by \cref{lem:optimization}.
If the two feasible values sum to $w_i$, the $i$th width of $C$ lies
in $[w_i,w_i+2]$. Hence $\operatorname{diam}\mathcal C\leq A\coloneqq
1+\sum_i(w_i+2)$.

\paragraph{Computing the Expectation Exactly.}
Each entry of $R_b^\top R_b$ has degree at most two in each $\xi_i$.
For this computation alone, replace each $\xi_i$ independently by
$-1/4$ with weight $4/11$ and $1/7$ with weight $7/11$. Both the mean
$0$ and second moment $1/28$ are preserved. Thus summing over all $2^d$
choices with product weights gives $\expect[R_b^\top R_b]$ exactly.
The identity holds for every table, so differentiating this finite sum
also gives the exact derivatives with respect to the table entries.

To bound the gradient, expand $f_b$ in the Fourier basis on the sign
cube, writing $[d]=\{1,\ldots,d\}$,
\[
 f_b(\vec x)=\sum_{S\subseteq[d]}\widehat{\vec b}_S\prod_{i\in S}x_i,
 \qquad
 \widehat{\vec b}_S=2^{-d}\sum_{\vec s}\vec b_{\vec s}\prod_{i\in S}s_i .
\]
The monomials in $\vec\xi$ are orthogonal with second moments $28^{-|S|}$.
Each degree-$k$ term of $f_b$
contributes to $k$ columns of $Df_b$, each time with degree $k-1$.
By Parseval's identity on the sign cube,
\begin{equation}\label{eq:table-derivative}
 \expect\norm{Df_b(\vec\xi)}_F^2
 =\sum_{S\ne\emptyset}|S|\,28^{1-|S|}\norm{\widehat{\vec b}_S}^2
 \leq\sum_S\norm{\widehat{\vec b}_S}^2=\norm b^2 .
\end{equation}

\paragraph{Correcting a Failed Test.}
Initialize $b$ to the constant table $U^*\vec x_0$ for any feasible
$\vec x_0$ found above. Return $b$ if it passes \cref{eq:cert}.
Otherwise symmetric elimination gives a nonzero rational $\vec v$
violating the inequality. For this direction put
\[
 Q(u)=\frac{\expect\norm{R_u\vec v}^2}{\norm{\vec v}^2},\qquad
 \ell(u)=-\frac{DQ(b)[u-b]}{2\max\{1,Q(b)\}} .
\]
We have $Q(b)>\delta^2$. We scale the negative gradient of $Q$ so
that $\norm{\nabla\ell}\leq1$. Indeed, by Cauchy--Schwarz and \cref{eq:table-derivative},
\[
 |DQ(b)[z]|=\frac{2\big|\expect\inner{R_b\vec v,Df_z(\vec\xi)\vec v}\big|}
                       {\norm{\vec v}^2}
 \leq 2\sqrt{Q(b)}\norm z .
\]
By convexity of $Q$,
\begin{equation}\label{eq:table-slack}
 2\ell(u)\geq\frac{Q(b)-Q(u)}{\max\{1,Q(b)\}}>\delta^2-Q(u).
\end{equation}
Indeed, if $Q(b)>1$, the fraction is at least $1-Q(u)$.
In particular, $\ell(u)>0$ for every certificate.

At the $t$th failure, write $b_t,\vec v_t,\ell_t$ for the current
table, direction and affine function. Take $b_{t+1}\in\mathcal C$ within
$\rho$ of the projection of $b_t+\alpha\nabla\ell_t$ onto $\mathcal C$, where
\[
 \alpha=h^2/2,\qquad \rho=\alpha h^2/(4A),\qquad
 T=\ceil{A^2/(\alpha h^2)} .
\]
Suppose all $T$ tests fail. For any $u\in\mathcal C$, exact projection
cannot increase the distance to $u$, and the approximation changes
its square by at most $2A\rho$ since both points lie in $\mathcal C$.
Thus
\[
 \norm{b_{t+1}-u}^2\leq\norm{b_t-u}^2
 -2\alpha\ell_t(u)+\alpha^2+2A\rho ,
\]
since $\ell_t(b_t)=0$. Summing gives
\begin{equation}\label{eq:comparison-table}
 \frac1T\sum_t\ell_t(u)
 \leq\frac{A^2}{2\alpha T}+\frac{\alpha}2+\frac{A\rho}{\alpha}
 \leq h^2 .
\end{equation}

\paragraph{Extracting a Cheap Stretch.}
For the directions $\vec v_t$ from the failed tests, return
\[
 H=\frac1T\sum_t H_t,\qquad
 H_t=\frac{(U\vec v_t)(U\vec v_t)^*}{\norm{U\vec v_t}^2}.
\]
Then $H\succeq0$, $\tr H=1$ and $\operatorname{im}H\subseteq E$.
Both $Q$ and $H_t$ are invariant under rescaling $\vec v_t$, so we
take $\norm{\vec v_t}=1$ only in the analysis. How much slack does
$b^\circ$ have in this direction? Expanding \cref{eq:table-slack}
using $\delta^2\geq1-2\eta$ and $\expect Df_{b^\circ}(\vec\xi)=Df_{b^\circ}(\vec 0)$ gives
\[
\begin{aligned}
 \ell_t(b^\circ)
 &\geq \frac{1-\expect\norm{R_{b^\circ}\vec v_t}^2}{2}-\eta\\
 &=\inner{\vec v_t,Df_{b^\circ}(\vec 0)\vec v_t}
    -\tfrac12\expect\norm{Df_{b^\circ}(\vec\xi)\vec v_t}^2-\eta\\
 &\geq (31/32)^2\sqrt{2/\pi}\,h\,\tr(H_tM)-(3+18/25+4)h^2 .
\end{aligned}
\]
The last line uses \cref{lem:witness}, $\norm{U\vec v_t}\geq31/32$
and $\eta=4h^2$.
Averaging and applying \cref{eq:comparison-table} to $b^\circ$ gives
$\tr(HM)\leq(8+18/25)(32/31)^2\sqrt{\pi/2}\,h<12h=3/(8j^2)$.

\paragraph{Projection and Bit Complexity.}
Round the \emph{target} $b_t+\alpha\nabla\ell_t$ to a dyadic table
$\widehat y$ within $\rho/2$. This moves the projection by at most
$\rho/2$. For each $\vec s$, use \cref{lem:optimization} to minimize
$\norm{U^*\vec x-\widehat{\vec y}_{\vec s}}^2/2$ over $K$ to additive
error $\rho^2/8$. With a \hyperref[sec:formulation]{bounded rational formulation}
we do this in the affine hull of the extended polytope.
By \cref{eq:projection}, each
image is within $\rho/2$ of $p_C(\widehat{\vec y}_{\vec s})$, so the
whole table is within $\rho/2$ in our norm.

Our gradient is $2^d$ times the array of partial derivatives. Its norm
is at most one, so each entry moves by at most $2^{d/2}\alpha$.
Thus a grid of bit length polynomial in $|I|$, $d$ and $\log(2+1/\rho)$
suffices. Each returned point has polynomial bit length.
Sums over signs may use $2^{O(d)}$ times as many bits, but rounding
prevents denominators from accumulating across iterations.
Since $A\leq1+2d+d\operatorname{diam}K\leq1+2d+dW(K)$ and
$T=O(A^2/\eta^2)$, all iterations, including exact rational
elimination and averaging the $H_t$, take time $2^{O(r)}\poly(|I|,j,W(K))$.
\end{proof}

\subsection{Covering from Sign Certificates}\label{sec:covering}
Following~\cite[Section~4.6]{LRR}, we match the target one block at a
time. A \emph{section} through the mean lets us keep earlier coordinates
fixed even though each certificate has its own coordinates and center.

\begin{theorem}\label[theorem]{thm:covering}
Let $K\subset\R^r$ be a nonempty compact convex set and $L$ a full-rank
lattice in $\R^r$. Let $0=E_0\subseteq\cdots\subseteq E_J=\R^r$ be spanned at each step
by vectors of $L^*$. Suppose that at each strict inclusion
$\tau(\proj_{E_{j-1}^\perp}L^*)\geq\beta_{j-1}>0$ and there is a
certificate for $K$ on $E_j$ with parameter $0<\eta_j<1$. Then
\[
 \mu(L,K)\leq
 \sum_{j:E_j\ne E_{j-1}}\frac{12}{\beta_{j-1}\eta_j^{3/2}}.
\]
\end{theorem}

\begin{proof}
For a strict inclusion $E_-=E_{j-1}\subsetneq E=E_j$, put
$F=E\cap E_-^\perp$, $P=\proj_E$ and $d=\dim E$. Let $b$ be the
certificate in $C=U^*K$ with parameter $\eta=\eta_j$.

\paragraph{A Random Point from the Certificate.}
Here we use the continuous density $\varphi$ from \cref{sec:criterion}
for the independent coordinates of $\vec\xi$. The certificate already
gives the contraction in \cref{lem:smoothing}. To obtain the
integration-by-parts identity, put
\[
 \vec X=f_b(\vec\xi),\qquad A=Df_b(\vec\xi),\qquad
 g_i=-\frac{\varphi'(\xi_i)}{\varphi(\xi_i)}
      =\frac{16\xi_i}{1-4\xi_i^2}.
\]
By symmetry $\expect\vec g=\vec 0$, and integrating $480t^2$ gives
$\expect g_i^2=40$. Independence then gives $\expect[\vec g\vec g^\top]=40I$.
Since $\varphi$ vanishes at the endpoints, integration by parts gives
for every smooth $\psi$,
\[
 \expect\inner{A\vec v,\nabla\psi(\vec X)}=\expect[\psi(\vec X)\inner{\vec v,\vec g}].
\]
Also $\vec a=\expect\vec X=f_b(\vec 0)=2^{-d}\sum_{\vec s}\vec b_{\vec s}$.
The entries affinely span $\R^d$ since $Df_b(\vec 0)$ is nonsingular,
so their average is interior to $C$.

\paragraph{Covering a Single Block.}
To preserve the coordinates in $E_-$, we may only use vectors of
$L\cap E_-^\perp$. Its dual is $\proj_{E_-^\perp}L^*$ since $E_-$
is spanned by dual vectors. Projecting the dual vectors spanning $E$
onto $E_-^\perp$ gives a spanning set for $F$. Thus
\begin{equation}\label{eq:block-dual}
 L'=\proj_F(L\cap E_-^\perp)\quad\text{is a full lattice in }F,\qquad
 (L')^*=F\cap\proj_{E_-^\perp}L^* .
\end{equation}
In particular, $\tau((L')^*)\geq\beta_{j-1}$. This bound persists in
the coordinates of the certificate. Indeed, $V=U^*|_E:E\to\R^d$ is an
isomorphism of norm at most one, so $((V|_F)^{-1})^*$ maps $(L')^*$
onto $(VL')^*$ without decreasing lengths or volumes.

Put $s=1-2\eta/3$. By the arithmetic--geometric mean inequality
applied to $1,1-\eta,1-\eta$, we have $(1-\eta)^2\leq s^3$.
Thus \cref{eq:cert} gives the contraction in \cref{lem:smoothing}
with this $A$. Taking $\vec R=\vec g$, the lemma gives
\[
 \mu(VL',(C-\vec a)\cap VF)\leq
 \frac{\sqrt{40}}{(1-s)^{3/2}\beta_{j-1}}
 =\frac{\sqrt{135}}{\beta_{j-1}\eta^{3/2}}
 \leq\frac{12}{\beta_{j-1}\eta^{3/2}}=:c_j.
\]
Choose $\vec a_j\in K$ with $U^*\vec a_j=\vec a$. Since $U^*=VP$,
we have $V^{-1}(C-\vec a)=P(K-\vec a_j)$. Applying $V^{-1}$ to the
covering, which holds at the stated scale by compactness, gives
\begin{equation}\label{eq:cover-block}
 F=L'+c_j\big(P(K-\vec a_j)\cap F\big).
\end{equation}

\paragraph{Combining the Blocks.}
Process the strict inclusions in order. By \cref{eq:cover-block},
split the residual component in $F$ into a lattice vector and a
point of the scaled section. Lift them to $L\cap E_-^\perp$ and
$c_j(K-\vec a_j)\cap E_-^\perp$, respectively, using the definition
of $L'$ and $E_-\subseteq E$. Subtracting them preserves earlier
components. The lattice vectors sum to a lattice vector and the
body vectors to a point of
\[
 \sum_j c_j(K-\vec a_j)=\Big(\sum_jc_j\Big)K-\sum_jc_j\vec a_j.
\]
Although the centers $\vec a_j$ can differ, the total translation is
independent of the target and does not affect covering.
This proves the theorem.
\end{proof}

%% file: Deterministic5 copy/4_ip.tex
We prove \cref{thm:oracle} first. The same algorithm will then give
both \cref{thm:ip,cor:cvp}.

\subsection{Grouping the Directions by Lattice Spacing}\label{sec:grouping}

Let $P\subseteq R_0 B_2^n$ be compact and convex, with $R_0\geq1$
a known integer. For now take the lattice to be $\Z^n$ and $n\geq1$.
Each call asks whether
$P\cap\cA$ contains an integer point for a rational affine space $\cA$.
If $\vec x_0\in\cA\cap\Z^n$, write
\[
 \cA=\vec x_0+V,\qquad r=\dim V,\qquad
 \cA\cap\Z^n=\vec x_0+L_{\Z},\quad L_{\Z}=V\cap\Z^n.
\]
An isomorphism $T:V\to\R^r$ defines our metric. In these coordinates
we ask whether $K$ meets $L$, where
\begin{equation}\label{eq:current-state}
       K=T((P\cap\cA)-\vec x_0),\qquad
       L=T L_{\Z},\qquad L^*=(T^{-1})^\top L_{\Z}^* .
\end{equation}
We store only the rational form $T^\top T$, even when $T$ is irrational.
At the root we take $\cA=\R^n$, $\vec x_0=\vec 0$ and $T=\sigma I$
with $\sigma=1/(10nR_0)$. Then $W(K)<2$ initially,
and the least singular value of $T$ stays at least $\sigma$ throughout.

\paragraph{Choosing the Scales.}
We take
\[
 B=2^{18},\qquad b_j=B\,64^j,\qquad
 J=\min\set{j\in\Z_{\geq1}:b_j/2>1/\sigma},\qquad
 q=\frac1{80J^2}.
\]
The covering bound at step $j$ is proportional to $j^6/b_{j-1}$.
Increasing the scale by $64$ offsets even the jump from $1^6$ to $2^6$.
We choose $B$ to make the sum less than one (\cref{eq:scale-cover}).

We branch only at scale $B$. At larger scales we test for covering
or stretch. By scale $J$ the directions span the space, and $q$ keeps
the quadratic error in \cref{lem:finite-stretch} small even at this scale.

\paragraph{Which Directions Enter at Scale $b_j$?}
As in the rectangle in \cref{sec:scales}, we want the most widely
spaced layers first. In~\cite[Section~2.4]{LRR} the scales are far
enough apart that independent searches give nested subspaces.
We obtain nesting directly by searching in the quotient by the
directions already found.

Start with $L'=0$. For $j=0,\ldots,J$, apply \cref{thm:one-scale}
to $L^*/L'$ at scale $b_j$ with $\kappa=1/16$. Whenever it returns a nonzero sublattice,
replace $L'$ by its full preimage and repeat at the same scale.
Once $L'=L^*$ or the test certifies $\tau(L^*/L')>b_j/2$, record
$L_j=L'$ and $E_j=\spn L_j$. Carry $L'$ to the next scale, skipping
the test if $L'=L^*$. Each enlargement preserves primitivity and
increases rank, so there are at most $r$ in all.

\begin{lemma}[Density Bounds at Each Scale]\label[lemma]{lem:flag}
At each completed scale,
\[
             \tau(L^*/L_j)>b_j/2,\qquad \tau(L_j^*)\geq 1/b_j.
\]
If $T$ has least singular value at least $\sigma$, then $L_J=L^*$.
\end{lemma}
\begin{proof}
The first inequality follows from the stopping condition and
$\tau(0)=\infty$. For the second, consider an enlargement
$L'\subsetneq L''$ at scale $b_j$. By \cref{thm:one-scale} every
nonzero quotient of $L''/L'$ has normalized determinant at most
$b_j$. Thus $\tau((L''/L')^*)\geq1/b_j$ by duality.
Projecting $(L'')^*$ onto $\spn L'$ gives $(L')^*$ with kernel
$(L''/L')^*$. Hence \cref{lem:det-projection} gives
\[
       \tau((L'')^*)\geq\min\{\tau((L')^*),\tau((L''/L')^*)\}.
\]
Induction over the enlargements gives the claim since the scales
are nondecreasing.

Finally, $L_{\Z}$ is primitive in $\Z^n$, so $L_{\Z}^*$ is generated
by the projections of the standard basis vectors onto $V$.
The inverse transpose of $T$ sends these to generators of $L^*$ of
length at most $1/\sigma$. If $L^*/L_J$ were nonzero, one of their
projections would generate a rank-one sublattice of normalized
determinant at most $1/\sigma<b_J/2$, violating the first inequality.
\end{proof}

For $j\geq1$ with $E_{j-1}\subsetneq E_j$, let
$F_j=E_j\cap E_{j-1}^\perp$ be the new directions. By \cref{eq:block-dual},
\[
 \big(\proj_{F_j}(L\cap E_{j-1}^\perp)\big)^*
 = F_j\cap\proj_{E_{j-1}^\perp}L^* = L_j/L_{j-1}.
\]
Here we used $L^*\cap E_j=L_j$. As $L_j/L_{j-1}$ is both a
sublattice of $L^*/L_{j-1}$ and a quotient of $L_j$,
\cref{lem:flag,eq:quotient-duality} give
\begin{equation}\label{eq:block-scale}
 b_{j-1}/2<\tau(L_j/L_{j-1})
 \leq\nd(L_j/L_{j-1})\leq b_j.
\end{equation}
Even if $E_j=E_{j-1}$, the lower bound on $\tau(L^*/L_j)$ increases.
This improves the covering bound for the next block (\cref{thm:covering}). The upper bound on
\emph{all} quotients of $L_j$ controls the cost of stretching
(\cref{eq:path-stretch}) and, at $j=0$, of branching.

\subsection{Bounding and Listing the Children}\label{sec:cost}
In~\cite[Section~3]{LRR} one first projects onto a larger space and
then chooses which coordinates of the projection to fix. Here we fix
all the projected coordinates as soon as we find them. A single Gaussian integral
bounds both the total weight of the sections and the weight of the
projection used to list them.

\begin{lemma}[Weight of the Sections]\label[lemma]{lem:branch}
Let $K\subseteq\R^r$ be nonempty, compact and convex, let $L$ be a full
lattice in a $d$-dimensional subspace $E$, and set
$K_{\vec u}=\{\vec z\in E^\perp:\vec u+\vec z\in K\}$ for $\vec u\in E$.
For every $a>0$,
\[
 W(\proj_E K)\leq W(K),\qquad
 \sum_{\vec u\in L}W(K_{\vec u})\leq (1+a)^{d/2}\rho(\sqrt a L)W(K).
\]
\end{lemma}
\begin{proof}
Integrate first in $E^\perp$. For any $\vec y,\vec u\in E$,
\begin{equation}\label{eq:cell}
 g(\vec y):=\int_{E^\perp}e^{-\pi\dist(\vec y+\vec z,K)^2}\dd\vec z
 \ \geq\ e^{-\pi\norm{\vec y-\vec u}^2}W(K_{\vec u}).
\end{equation}
Indeed, replacing $K$ by $\vec u+K_{\vec u}$ can only decrease the
integral, and the two squared distances then add. Taking $\vec u$
nearest to $\vec y$ in $\proj_E K$ gives $W(K_{\vec u})\geq1$.
Integrating over $\vec y$ proves the first claim.

For the second, multiply \cref{eq:cell} by $e^{-\pi a\norm{\vec y-\vec u}^2}$,
sum over $\vec u\in L$ and integrate. By \cref{eq:poisson},
\[
 (1+a)^{-d/2}\sum_{\vec u\in L}W(K_{\vec u})
 \leq\int_E g(\vec y)\rho\big(\sqrt a(L-\vec y)\big)\dd\vec y
 \leq \rho(\sqrt a L) W(K).
\]
\end{proof}

When $\tau(L)\geq1/B$, \cref{lem:mass} gives
\begin{equation}\label{eq:branch-mass}
 \rho(\sqrt a L)\leq (1+eB^2/a)^{d/2}.
\end{equation}
Taking $a=\sqrt e\,B$ balances the two factors in \cref{lem:branch},
so
\begin{equation}\label{eq:children}
 \sum_{\vec u\in L}W(K_{\vec u})\leq(1+\sqrt e\,B)^d W(K)
 \leq C^d W(K),\qquad C=2B .
\end{equation}

Since every nonempty section has weight at least one, \cref{eq:children}
also bounds their number. We adapt the enumeration method of Dadush,
Peikert, and Vempala~\cite[Section~4.2]{DPV}. We can use a fixed grid
in the current metric. The weight bounds the number of cells and the
Gaussian mass bounds the number of lattice points per cell.

\begin{lemma}[Listing the Children]\label[lemma]{lem:listing}
Let $K\subseteq\R^r$ be nonempty, compact and convex, $E$ a subspace
of dimension $d\geq1$, and $L$ a full lattice in $E$ with
$\tau(L)\geq1/B$. In rational metric coordinates, given a bounded
rational formulation of $K$, we can list $L\cap\proj_E K$ without
repetition in deterministic time $2^{O(d)}W(K)\poly(|I|)$.
Given instead a strong separation oracle and known inner and outer
balls, we can list a superset in $L$ of size $2^{O(d)}W(K)$ without
repetition in the same time.
\end{lemma}
\begin{proof}
Put $Y=\proj_E K$. By \cref{lem:branch}, $W(Y)\leq W(K)$.
Orthogonalize a rational basis of $E$ and rescale by powers of two
to lengths in $[1,2]$. The closed unit grid cubes in these coordinates
have disjoint interiors, volume at least one and diameter at most $2\sqrt d$.

\paragraph{Finding the Grid Cells.}
Start at a cube containing the projection of a known point in $K$.
Test the $2d$ face neighbors of each accepted cube as
in~\cite[Algorithm~7]{DPV}. With a formulation, accept $Q$ if
$Q\cap Y\ne\emptyset$ by linear programming. With an oracle, we allow
extra candidates as in~\cite[Theorem~5.2.6]{DadushThesis} and use
the distance test of~\cite[Sections~5.4--5.5]{LRR}. Minimize
$\dist(\proj_E\vec x,Q)^2$ over $K$ to additive error $1/4$ by
\cref{lem:optimization}. Accept if the objective at the returned point
is at most $1/2$. In grid coordinates the objective is a sum of
squared distances to intervals with rational weights in $[1,4]$.
Clipping each projected coordinate to its interval gives both the
value and the gradient exactly.

Every cube meeting $Y$ passes. To reach it follow a segment in $Y$
from the starting point. At simultaneous crossings, including endpoints,
change one coordinate at a time. All intermediate cubes contain the
crossing point. Every accepted cube lies within $1+2\sqrt d$ of $Y$,
so there are at most $e^{\pi(1+2\sqrt d)^2}W(Y)\leq 2^{O(d)}W(K)$.

\paragraph{Listing the Points in a Cube.}
The cube lies in the ball of radius $\sqrt d$ about its center
$\vec c$. Each lattice point in this ball contributes at least
$e^{-\pi d}$ to $\rho(L-\vec c)$.
Thus the ball contains at most $e^{\pi d}\rho(L)=2^{O(d)}$ points by
\cref{eq:poisson,eq:branch-mass} with $a=1$. In lattice coordinates it is a rational
ellipsoid with matrix $G/d$, where $G$ is the Gram matrix. We can
therefore list the points in time $2^{O(d)}\poly(|I|)$
by \cref{thm:enumerate}.

Keep each point only in its unique half-open cube, closed on the left.
For every point of $L\cap Y$ we visit this cube. With a formulation,
remove extra points by testing membership in $Y$ by linear programming.

Coordinate linear programs or the outer ball bound $Y$. By Cramer's
rule the basis changes, grid indices, centers and lattice coordinates
have polynomial bit length. A binary trie records the visited indices
in polynomial time per cube.
\end{proof}

%% file: Deterministic5 copy/6_oracle.tex
\subsection{Finding a Lattice Point with a Separation Oracle}\label{sec:oracle}
\begin{proof}[Proof of \cref{thm:oracle}]
If $n=0$, query the origin. Otherwise we work in lattice coordinates,
using
\[
 P\cap L\ne\emptyset\quad\Longleftrightarrow\quad
 P'\cap\Z^n\ne\emptyset,\qquad
 P'=\set{\vec z\in\R^n:B_{\mathrm{lat}}\vec z\in P}.
\]
To test $\vec x\in P'$, query at $B_{\mathrm{lat}}\vec x$.
A separating normal $\vec a$ pulls back to $B_{\mathrm{lat}}^\top\vec a$.
If this is zero, then $\inner{\vec a,\cdot}$ vanishes on $\spn L$
and is strictly negative on $P$, so we reject.

Inverting a nonsingular row block of $B_{\mathrm{lat}}$ gives a rational
left inverse $A$ of polynomial bit length. For $\vec z\in P'$,
$\norm{\vec z}=\norm{AB_{\mathrm{lat}}\vec z}\leq R_0\sum_{i,j}|A_{ij}|$.
Round this bound up to an integer. We now work with $\Z^n$ and write
$P,R_0$ for the new set and radius, keeping $I$ fixed.

\Needspace{8\baselineskip}
\paragraph{Preparing a Section.}\label{sec:prepare}
To optimize over a section we need a relative inner ball.
Following~\cite[Section~5.1]{LRR}, we start each call with two steps.
\begin{enumerate}
\item Reject if $\cA$ misses the outer ball. Use \cref{thm:normal-forms}
to write $\cA\cap\Z^n=\vec x_0+F\Z^r$, with $r=\dim\cA$ and $F$ a
basis of $L_{\Z}$, or reject if this intersection is empty.
If $r=0$, return the oracle's answer at $\vec x_0$.
\item Apply \cref{lem:inner-layer}. Reject on a certificate of emptiness.
If we obtain a layer containing all feasible integer points, replace
$\cA$ by that layer, restrict $T$ to its direction space and repeat.
Otherwise we have a relative inner ball of radius $r_0$ centered at $\vec c$.
\end{enumerate}
Identify the image of each restriction of $T$ isometrically with
Euclidean space of the new dimension. In the basis $TF$, a query
$\vec z$ to $K$ is a query at $\vec x_0+F\vec z$ to $P$. A separating
normal $\vec a$ pulls back to $F^\top\vec a$, nonzero since the
section contains $\vec c$. Write $F^+=(F^\top F)^{-1}F^\top$. For
\cref{lem:optimization} in these coordinates take inner and outer balls
with center $F^+(\vec c-\vec x_0)$ and radii
$r_0/\norm F_{\op}$ and $2R_0\norm{F^+}_{\op}$, respectively.
For rational bounds replace each norm by the sum of absolute entries.
A restart changes only the metric, so we keep $\cA,\vec x_0,F$ and
these balls.

\begin{algorithm}[!htb]
\caption{\textsc{Feasible}$(\cA,T)$ for a Compact Convex Set $P$}\label{alg:ip}
\small
\begin{algorithmic}[1]
\Require A recursive state $(\cA,T)$ as in \cref{sec:grouping}, initially $(\R^n,\sigma I)$.
\Statex \hspace{\algorithmicindent}The least singular value of $T$ is at least $\sigma$, and $\tau(L^*)\geq1$.
\Ensure Accept if and only if $P\cap\cA$ contains an integer point.
\State \hyperref[sec:prepare]{Prepare the section} using \cref{lem:inner-layer}. Return any decision reached there.
\State \phantomsection\linelabel{line:rebuild}Form $K,L,L^*$ by \cref{eq:current-state} and construct $L_0,E_0$ at scale $B$ (\cref{sec:grouping,thm:one-scale}).
\If{$L_0\ne0$} \Comment{Branch on the projection onto $E_0$.}
  \State Set $E\gets E_0$ and $L_E\gets\proj_E L$.
  \State List a superset of $L_E\cap\proj_E K$ in $L_E$ using \cref{lem:listing}.
  \For{each listed point $\vec u$}
    \State $\cA'\gets\{\vec x\in\cA:\proj_E T(\vec x-\vec x_0)=\vec u\}$.
    \State Restrict $T$ to the direction space of $\cA'$ to obtain $T'$ with image $E^\perp$.
    \If{\Call{Feasible}{$\cA',T'$} accepts}
      \State \textbf{accept}
    \EndIf
  \EndFor
  \State \textbf{reject}
\EndIf
\For{$j=1,\ldots,J$} \Comment{Test each larger projection.}
  \State Starting from $L_{j-1}$, construct $L_j,E_j$ at scale $b_j$ (\cref{sec:grouping}).
  \If{$E_j\ne E_{j-1}$}
    \State Apply \cref{thm:step} to $K,E_j,j$ to find a sign certificate or a cheap stretch.
    \If{the search returns a stretch $H$}
      \State Form the stretched metric $G'\gets T^*(I-qH)^{-1}T$.
      \State \hyperref[sec:round-metric]{Round $G'$ outwards} (page~\pageref{sec:round-metric}) and let $T$ represent the rounded metric.
      \State \textbf{go to} line~\ref{line:rebuild} \Comment{Recompute the subspaces in the new metric.}
    \EndIf
  \EndIf
\EndFor
\State \textbf{accept} \Comment{The certificates imply covering by \cref{thm:covering}.}
\end{algorithmic}
\end{algorithm}

\Needspace{5\baselineskip}
\paragraph{Correctness.}
Preparation preserves all feasible integer points. At a branch,
$L_E=L_0^*$ by primitivity, so $\tau(L_E)\geq1/B$ by \cref{lem:flag}.
Thus \cref{lem:listing} applies. Each feasible integer point belongs
to exactly one child and extra candidates give empty sections.
Subtracting a lattice lift of $\vec u$ leaves a
translate of $K_{\vec u}$ and the lattice $L\cap E^\perp$ with dual
$L^*/L_0$. The rank drops by $d=\dim E$, and the total weight is at
most $C^dW(K)$ by \cref{eq:children}.

Changing the metric preserves feasibility. If we reach the last line,
$E_0=0$, $E_J=\R^r$ and each strict inclusion has a certificate with
$\eta_j=1/(256j^4)$. Applying
\cref{lem:flag,thm:covering} with $\beta_{j-1}=b_{j-1}/2$ gives
\begin{equation}\label{eq:scale-cover}
 \mu(L,K)
 \leq\frac{24\cdot 2^{12}}{B}\sum_{j\geq1}\frac{j^6}{64^{j-1}}
 \leq\frac{24\cdot 2^{12}}{B}\left(1+\frac43\right)=\frac78<1 .
\end{equation}
The first two summands are one. From the second onwards the ratio
of consecutive terms is at most $(3/2)^6/64<1/4$.
Thus $L+tK=\R^r$ for some $0<t<1$.
Since $K$ contains the translate $(1-t)\vec z+tK$ for any $\vec z\in K$,
every translate of $K$ meets $L$.

\paragraph{The Metric Invariants.}
The least singular value of $T$ starts at $\sigma$ and never decreases.
We also have $\tau(L^*)\geq1$ on entry to each call and after every
stretch. Indeed, this holds at the root, and at a branch the new dual
is $L^*/L_0$, with $\tau(L^*/L_0)>B/2$ by \cref{lem:flag}.
Forced layers can violate the bound during preparation. But we stretch
only if $L_0=0$, which already gives $\tau(L^*)>B/2$.

We round outwards, multiplying
squared lengths by factors in $[1,1+q^2/n]$. Including rounding,
the stretch expands lengths by factors between one and
$\sqrt{(1+q^2/n)/(1-q)}<2$. The inverse transpose therefore
contracts $k$-volumes by a factor of at most $2^k$, giving
$\tau(L^*)>B/4$ in the new metric.

\paragraph{The Cost of One Stretch.}
Put $s=q/2$ and $S=(I-qH)^{-1/2}$. By \cref{lem:finite-stretch,thm:step},
stretching by $S$ increases the log weight by at most
$3s/(8j^2)+q^2/2$. Rounding is a further expansion of determinant
at most $(1+q^2/n)^{r/2}\leq e^{q^2/2}$. Thus the rounded body $K'$
satisfies
\begin{equation}\label{eq:stretch}
 \ln\frac{W(K')}{W(K)}
       \leq\frac{3s}{8j^2}+q^2\leq\frac{2s}{5j^2},
\end{equation}
where we used $q^2=2sq$ and $q\leq1/(80j^2)$.

\paragraph{The Cost of All Stretches on a Path.}
We count each call and each restart as a node. Since \cref{eq:stretch}
charges more at small indices, we bound the total stretch at indices
$i\leq j$ for each $j$, as in~\cite[Sections~2.7--2.8]{LRR}.
Fix $1\leq j\leq J$ and a finite path from the root. From just before
the first stretch through the last, track a primitive $L'\subseteq L^*$,
initially zero. Measure dual lengths in units of $B/4$, so our potential is
\[
 \Phi(L')=(4/B)^{\rank L'}\det L'.
\]
This normalization will make the cost of stretching independent of $B$.

Just before a stretch at index $i\leq j$, enlarge $L'$ to the primitive
closure of $L'+L_i$. If this adds $k$ dimensions, then
\begin{equation}\label{eq:det-potential}
 \frac{\det(L'+L_i)}{\det L'}
 =\det(\proj_{(\spn L')^\perp}L_i)
 \leq\det(L_i/(L_i\cap L'))\leq b_j^k .
\end{equation}
Here we used \cref{lem:det-projection,eq:quotient-duality,lem:flag}
and $b_i\leq b_j$. Primitive closure can only decrease determinant,
so the enlargement multiplies $\Phi$ by at most $(4b_j/B)^k$.
Write $L'$ for the enlarged lattice. Since
$\operatorname{im}H\subseteq E_i\subseteq\spn L'$, the dual map
$S^{-1}$ multiplies $\det L'$ by $1/\det S\leq e^{-s}$.
Other stretches and outward rounding cannot increase $\det L'$.

Between consecutive stretches,
branches and forced layers restrict the primal lattice to $L\cap U$
for a single subspace $U$ spanned by lattice vectors. The new dual is
$\proj_U L^*=L^*/L''$ with $L''=L^*\cap U^\perp$. Project $L'$ onto
$U$ and take its primitive closure. By \cref{lem:det-projection} its
new determinant is at most $\det L'/\det(L'\cap L'')$. If the rank
drops by $\ell$, then $\det(L'\cap L'')\geq(B/4)^\ell$ since
$\tau(L^*)>B/4$ just after the preceding stretch. Thus $\Phi$ cannot
increase, even if intermediate restrictions violate the density bound.

Projection cannot increase the codimension of $L'$, and each enlargement
reduces it by $k$. Thus $\sum k\leq n$. Since $\Phi$ starts at one
and is at least one after the last stretch, we obtain
\begin{equation}\label{eq:path-stretch}
 A_j\coloneqq\sum_{\text{stretches at indices }i\leq j}s
 \leq n\ln(4b_j/B)=(2+6j)n\ln 2 .
\end{equation}
Taking $j=J$ and $s=1/(160J^2)$ bounds the depth by
$160nJ^2(2+6J)\ln 2+n$, including at most $n$ dimension drops.

\paragraph{The Total Weight at Each Depth.}
For each node let $D$ be the sum of the bounds $2s/(5i^2)$ in
\cref{eq:stretch} along the path to it, where $i$ is the index of
each stretch. With $w_j=1/j^2$ for $1\leq j\leq J$ and
$w_{J+1}=0$, summation by parts and \cref{eq:path-stretch} give
\[
 \tfrac52 D=\sum_{j=1}^J(w_j-w_{j+1})A_j
 \leq n\ln 2\left(2+6\sum_{j=1}^J w_j\right)
 \leq \tfrac{25}2 n\ln 2 ,
\]
since $\sum_j w_j\leq1+1/4+\int_2^\infty x^{-2}\dd x=7/4$.
Give the node weight $C^r e^{-D}W(K)$, measuring $r,K$ on entry,
before any forced layers. At a stretch the increase in
$D$ pays for \cref{eq:stretch}. A layer restriction cannot increase
$W$ by \cref{eq:cell}, and at a branch the drop in $C^r$ pays for
all children by \cref{eq:children}. The initial body lies in a cube
of side $2\sigma R_0$, so $W(K)\leq(1+2\sigma R_0)^n<2$. Thus the
total node weight at each depth is at most $2C^n$. Undoing the
factor $e^{-D}$ gives, for every finite prefix of the tree,
\begin{equation}\label{eq:budget}
 \sum_{\text{nodes at a given depth}} W(K)
 \leq U_0\coloneqq 2C^n 2^{5n}=2^{24n+1} .
\end{equation}

\paragraph{Storing the Affine Lattice.}\label{sec:node}
On entry to a call or after a stretch, $\tau(L^*)\geq1$,
$\det L_{\Z}\geq1$ and the lower bound $\sigma$ on singular values give
\[
   1\geq\det L=|\det T|\det L_{\Z}\geq\sigma^r\det L_{\Z},
   \qquad \norm T_{\op}\leq\sigma^{1-r}\quad(r>0).
\]
We normalize the affine description on entry to each call. By Cauchy--Binet,
every maximal minor of an integer basis of $L_{\Z}$ is at most
$\sigma^{-r}$ in absolute value. Use \cref{thm:normal-forms} to reduce
an invertible row block to Hermite normal form by column operations.
The block now has polynomial bit length, as do the remaining rows by Cramer's
rule, since their coordinates relative to this block are ratios of
maximal minors. Write $F$ for the resulting basis. Reduce an integer
lift $\vec x_0$ modulo $F$ into the fundamental parallelepiped based
at the point of $\cA$ nearest the origin. This point has norm at most
$R_0$ whenever the section meets the outer ball. Thus $\norm{\vec x_0}$
is at most $R_0$ plus the sum of the basis lengths. This gives equations
of polynomial bit length for $\cA$.

During preparation append at most $n$ equations
$\inner{\vec a,\vec x}=k$ with $\norm{\vec a}\leq3Q$ by
\cref{lem:inner-layer}. Reject if $|k|>R_0\norm{\vec a}$.
Recompute $\vec x_0$ and $F$ from this system by \cref{thm:normal-forms}.
This keeps their bit lengths polynomial even when $\tau(L^*)$ is small.

\paragraph{Rounding the Metric.}\label{sec:round-metric}
Only temporary quantities such as $H$ may need exponentially many
bits. In the basis $TF$ of $L$ the Gram matrix is
$G=(TF)^\top TF$ and the dual basis has Gram matrix $G^{-1}$.
All projections, restrictions and branching equations are rational
in these coordinates. Write $H$ also for the rational matrix returned
by \cref{thm:step} in this basis. Self-adjointness gives
$H^\top G=GH$. In the basis $F$, the stretched metric $G'$ of
\cref{alg:ip} therefore has Gram matrix
\[
                         G_1=F^\top G'F=G(I-qH)^{-1}.
\]
Even if $H$ uses $2^{O(n)}\poly(|I|)$ bits, the inversion and
multiplication fit in the same time bound.

We round outwards as in~\cite[Section~5.3]{LRR}. The ambient matrix
$(F^+)^\top G_1 F^+$ extends the stretched form by zero on $V^\perp$.
Round its entries symmetrically to the coarsest dyadic mesh
$\xi\leq q^2\sigma^2/(4n^2)$ and add $n\xi I$. The rounding error
before this addition has operator norm at most $n\xi$. Thus the change
lies between zero and $2n\xi I$, at most $q^2/n$ times the stretched
form on $V$ since the latter dominates $\sigma^2 I$ there. The bound
on $\norm T_{\op}$ and the fixed mesh give a polynomial encoding for
the rounded ambient matrix. Between stretches we restrict this same
matrix directly to the current basis $F$. We discard $H$ and $G_1$
after rounding.

\paragraph{Storing the Dual Sublattices.}
The dual basis has least singular value
$\lambda=1/\sqrt{\norm G_{\op}}$, so $\log(2+1/\lambda)$ is polynomial.
Every intermediate rank-$k$ sublattice $L'$ at scale $b_j$ has
$\det L'\leq b_j^k$ by multiplying successive quotient determinants.
Since the basis expands $k$-volumes by at least $\lambda^k$, the
maximal minors in dual coordinates are bounded by $(b_j/\lambda)^k$.
After each enlargement, reduce the basis as above. Since $L'$ is
primitive, extend its basis to one of $L^*$ by Hermite reduction
as in \cref{thm:normal-forms}. Project the added vectors to
obtain a basis of $L^*/L'$. Thus the inputs to
\cref{thm:one-scale,lem:listing} have polynomial bit length, as do the
Lipschitz bounds obtained from the metric, the balls found in
\hyperref[sec:prepare]{preparation}, the grid indices and the rounded targets.

\paragraph{Total Running Time.}
At a node of initial rank $r$ we make at most $r+J+1$ calls to
\cref{thm:one-scale} and at most $J$ calls to \cref{thm:step}.
If $K\ne\emptyset$ on entry, $W(K)\geq1$ pays for preparation,
which cannot increase the weight. Thus \cref{lem:listing} and the
preceding bit bounds give a cost of at most
$2^{O(n)}\poly(|I|)W(K)^c$ for an absolute constant $c\geq1$.
At each depth \cref{eq:budget} gives
$\sum_K W(K)^c\leq(\sum_K W(K))^c\leq U_0^c=2^{O(n)}$.
If $K=\emptyset$ on entry, the call terminates during preparation in
polynomial time. An empty root thus costs polynomial time. Each branch
pays for its empty children from the bound of $2^{O(d)}W(K)$ listed
candidates. The depth is polynomial since $J=O(1+\ln(nR_0))$.

\paragraph{Recovering a Point.}
After a positive decision, follow~\cite[Section~5.7]{LRR}.
For each coordinate $i$ in turn, binary search for the least integer
$t\in[-R_0,R_0]$ for which $x_i\leq t$ preserves feasibility, then
fix $x_i=t$. Test the added constraints before querying the oracle.
The same outer radius works for all $O(n\log(2R_0))$ decisions.
Map the resulting point back by $B_{\mathrm{lat}}$.
\end{proof}

%% file: Deterministic5 copy/7_cvp.tex
\subsection{Integer Programming and Closest Vectors}\label{sec:applications}
In each proof, $I$ denotes the original $\ip$ or $\cvp$ instance.
In \cref{thm:oracle} we take $R_0\geq2^{|I|}$ so that the explicit
input has at least $|I|$ bits. This allows oracle replies of length
polynomial in $|I|$ and the query length.

\Needspace{6\baselineskip}
\begin{proof}[Proof of \cref{thm:ip}]\phantomsection\label{proof:ip}
Clear denominators and use \cref{thm:oracle} with the identity basis.
For ordinary $\ip$, follow~\cite[Section~5.8]{LRR}. Test feasibility
in the box $[-U,U]^n$ of \cref{lem:ip-box}. A violated row separates.

If feasible, solve $A\vec d\leq\vec 0$, $-\inner{\vec c,\vec d}\leq-1$
by linear programming, using the \emph{original} constraints.
A rational solution scales to an integral improving direction, so
the objective is unbounded. Otherwise \cref{lem:farkas} gives
$\vec\lambda\geq\vec 0$ with $A^\top\vec\lambda=\vec c$ since the last
multiplier must be one. Thus $\inner{\vec c,\vec x}\leq\inner{\vec\lambda,\vec b}$
on the original polyhedron, so the box contains an optimum by \cref{lem:ip-box}.

For a bounded formulation $A\vec x+D\vec y\leq\vec b$ with continuous
$\vec y$, linear programming tests real feasibility and gives a common
integer bound $U$ on all $|x_i|$. To test integer feasibility we need
only separate in the $\vec x$ coordinates. If a query $\vec x$ admits
no $\vec y$, apply \cref{lem:farkas} with $\vec h=\vec b-A\vec x$.
Then $A^\top\vec\lambda$ separates $\vec x$ from every feasible $\vec z$ since
\[
 \vec\lambda^\top A\vec x=\vec\lambda^\top\vec b+1
 >\vec\lambda^\top\vec b\geq\vec\lambda^\top A\vec z .
\]
In either case a finite optimum is an integer in
$[-U\norm{\vec c}_1,U\norm{\vec c}_1]$. Find it by binary search,
keeping a witness at the best feasible threshold. This takes polynomially
many calls. Recover $\vec y$ by linear programming if needed.
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of \cref{cor:cvp}]\phantomsection\label{proof:cvp}
Scale $B$ and $\vec t$ by a common denominator. Write $L=B\Z^n$ for
the scaled lattice and put
\[
 F(\vec x)=
 \begin{cases}
   \sum_i |x_i-t_i|^p & \text{if }p<\infty,\\
   \norm{\vec x-\vec t}_\infty & \text{if }p=\infty.
 \end{cases}
\]
Since $F$ is integral on $L$, use \cref{thm:oracle} to binary
search for the least integer $D\in[0,F(\vec 0)]$ such that
$K_D=\set{\vec x\in\R^m:F(\vec x)\leq D}$ meets $L$.
Undoing the scaling on the returned point gives a closest vector.

Each $K_D$ is compact and convex. Since $D$ is a nonnegative integer,
$\norm{\vec x-\vec t}_\infty\leq D$ on $K_D$, so we can take
$R_0=\max\{2^{|I|},\norm{\vec t}_1+mD\}$.

At a rational query $\vec x$ with $F(\vec x)>D$, put $\vec r=\vec x-\vec t$.
For finite $p$, let $\vec g$ have coordinates
$g_i=p\operatorname{sign}(r_i)|r_i|^{p-1}$ when $r_i\ne0$ and $g_i=0$
otherwise. This choice also works for $p=1$. For $p=\infty$, take
$\vec g=\operatorname{sign}(r_j)\vec e_j$ for any $j$ maximizing $|r_j|$,
where $\vec e_j$ is the $j$th standard basis vector.
In either case the subgradient inequality gives
\[
 \inner{\vec g,\vec x-\vec y}\geq F(\vec x)-D>0
 \qquad(\vec y\in K_D).
\]
Thus $\vec g$ separates. For each fixed $p$ under consideration,
$F(\vec 0)$ has polynomial bit length, and we compute $F(\vec x)$
and $\vec g$ exactly in polynomial time in $|I|$ and the query length.
\end{proof}